\documentclass[12pt,a4paper]{article}
\usepackage[margin=32mm,headheight=16pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr,mathrsfs}
\definecolor{ink}{RGB}{23,54,83}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{164,64,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The joint ergodicity classification problem},pdfauthor={David Ganz},pdfsubject={A tree criterion and a logarithmic threshold},pdfkeywords={Joint ergodicity, coanalytic completeness, translation invariance, Gaussian systems, sequences}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\cE}{\mathcal E}
\newcommand{\cW}{\mathcal W}
\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\cC}{\mathcal C}
\newcommand{\cV}{\mathcal V}

\newcommand{\WF}{\mathsf{WF}}
\newcommand{\Tr}{\mathsf{Tr}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dw}{D_{\mathrm w}}
\newcommand{\bp}{\boldsymbol{\Pi}^{1}_{1}}
\newcommand{\bs}{\boldsymbol{\Sigma}^{0}_{3}}
\newcommand{\ee}{\mathrm e}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}{\frac1N\sum_{n=1}^N}
\newcommand{\restr}{\mathord{\upharpoonright}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The joint ergodicity\\classification problem\par}
\medskip
{\large\color{sea}A tree criterion and a logarithmic threshold\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}

\begin{abstract}
Which tuples of integer sequences have the following property on every commuting system? Joint ergodicity holds exactly when the product sequence and all pairwise differences are ergodic in norm. We give a necessary and sufficient condition using a tree of finite periodic colorings. For every tuple length at least two, the class is complete coanalytic. This persists for positive sequences tending to infinity under any prescribed positive integer bound tending to infinity.

Under asymptotic invariance of the empirical law in the diagonal direction, the pair problem reduces to a weak-to-strong implication for a single transformation. For strictly increasing pairs in the window $[n,n+h(n)]$ with $h(n)=o(n)$, we obtain a sharp transition. If $h(n)/\log n$ tends to infinity, the class is complete coanalytic even with increments in $\{1,2\}$. If $h$ tends to infinity but the ratio has finite lower limit, membership has a density criterion and is complete at the third additive Borel level.

The lower bound uses finite trigonometric products to associate a continuous spectral measure to each infinite branch. Each encoded failure has a witness with the same weakly mixing Gaussian transformation in all slots. Continuum many fixed standard systems are necessary to detect them all.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.25em}}
\makeatother
\small\tableofcontents
\endgroup
\clearpage

\section{The question and the results}\label{sec:intro}

Consider two samplings of one orbit, both running at nearly unit speed, with the gap between the two times tending to infinity. Even in this setting there are two distinct ways for their difference to average to equilibrium. Its correlations with each fixed observable may converge while its mean square stays bounded away from zero along a subsequence. In a joint average the other time coordinate can hide precisely this discrepancy.

We study how far the classical product and difference tests extend to arbitrary sequences. The main result gives an exact criterion in terms of finite initial segments and determines the descriptive complexity of the answer. In the nearly unit speed setting it also identifies the growth rate at which the difficulty changes.

\subsection{Three tests on the same system}

Write $\N=\{1,2,\ldots\}$ and $\N_0=\{0,1,\ldots\}$. Fix $\ell\ge1$. Our parameter space is
\[
 \mathscr S_\ell=(\Z^\ell)^{\N}.
\]
For $a\in\mathscr S_\ell$ write $a(n)=(a_1(n),\ldots,a_\ell(n))$. A system consists of commuting invertible probability preserving transformations $T_1,\ldots,T_\ell$ of a standard probability space $(X,\mathcal X,\rho)$. We use the same letter for the action $Tf=f\circ T$ on functions. Put $U_i(n)=T_i^{a_i(n)}$. Let $P_0$ be the orthogonal projection onto constants on the space in use.

The three assertions below concern this one system. All function spaces are complex.
\begin{itemize}
\item $J$ denotes joint ergodicity. For every $f_1,\ldots,f_\ell\in L^\infty(\rho)$,
\[
 \av\prod_{i=1}^\ell U_i(n)f_i
       \longrightarrow \prod_{i=1}^\ell\int f_i\,d\rho
       \quad\text{in } L^2(\rho).
\]
\item $P$ denotes product ergodicity. On $L^2(\rho^{\otimes\ell})$,
\[
 \av \bigotimes_{i=1}^\ell U_i(n)\longrightarrow P_0
                   \quad\text{strongly}.
\]
\item $D$ denotes simultaneous difference ergodicity. For every $i\ne j$,
\[
 \av U_i(n) U_j(n)^{-1}\longrightarrow P_0
             \quad\text{strongly on }L^2(\rho).
\]
\end{itemize}
Strong convergence means convergence in norm on every vector. Requiring it only on bounded inputs gives the same condition by density and contractivity. Write $\dw$ for the version of $D$ with weak operator convergence. The order of the pair in $D$ is immaterial. The reversed average is the adjoint, and the averages are normal with the constants as a reducing space.

The object of study is
\begin{equation}\label{eq:class}
 \cE_\ell=\{a\in\mathscr S_\ell:
           \text{on every system, } J\ \Longleftrightarrow\ P\text{ and }D\}.
\end{equation}
In particular, if $J$ and $P$ both fail on some system, that system gives no obstruction to membership. Either $J$ or $P$ forces every $T_i$ to be ergodic, by testing a single invariant indicator with the other inputs equal to one. Consequently one may restrict \eqref{eq:class} to individually ergodic transformations.

For $\ell=1$ the class is the whole space. For $\ell\ge2$ it contains, for instance, the all-zero tuple. On every nontrivial probability space this tuple fails both $J$ and $P$. This example separates the quantifiers in \eqref{eq:class} from the requirement that $J$ itself hold on every system of individually ergodic transformations.

\subsection{Main results}

Give the integers the discrete topology and all sequence spaces the product topology. A tree on $\N_0$ is a collection of finite words closed under taking initial segments. It is well founded if it has no infinite branch. A coanalytic set has a complement that can be written as the projection of a closed set with one extra sequence of natural numbers. Completeness below refers to continuous reductions from zero-dimensional Polish spaces. We include the needed facts in Section~\ref{sec:descriptive}.

\begin{main}[Classification]\label{thm:class}
There is a continuous map $a\mapsto\cT(a)$ to trees such that
\[
 a\in\cE_\ell\quad\Longleftrightarrow\quad\cT(a)\in\WF,
\]
where $\WF$ is the set of well-founded trees. Each membership bit is given by a finite test using only an initial segment of $a$ and periodic colorings of explicitly bounded size. On every analytic subset of $\cE_\ell$ the tree ranks have a common countable bound.

For every $\ell\ge2$, $\cE_\ell$ is $\bp$-complete. For every $g\colon\N\to\N$ tending to infinity, this remains true upon requiring
\[
  1\le a_i(n)\le g(n),\qquad \lim_{n\to\infty}a_i(n)=\infty
  \quad(1\le i\le\ell).
\]
\end{main}

The criterion eliminates the quantifier over measure preserving systems. It retains a quantifier over infinite paths. The lower bound shows that no Borel criterion can replace it on all sequences. In particular, no description by countable Boolean operations on finite observations characterizes the class.

To state a second form of the result, for any integer sequence $d$ and transformation $R$ put
\[
   M_N(R,d)=\av R^{d(n)}.
\]
Write $d\in\cW$ if on every ergodic system with one invertible transformation $R$,
\begin{equation}\label{eq:upgrade}
 M_N(R,d)\longrightarrow P_0\ \text{weakly}
 \quad\Longrightarrow\quad
 M_N(R,d)\longrightarrow P_0\ \text{strongly}.
\end{equation}
Let $\mu_N=N^{-1}\sum_{n\le N}\delta_{a(n)}$. For a signed mass function on a countable space we use the sum of absolute masses as norm. Translation by $v$ is denoted by $\tau_v$.

\begin{main}[Diagonal translation]\label{thm:diagonal}
Suppose $\ell\ge2$ and
\begin{equation}\label{eq:diag}
 \|\tau_v\mu_N-\mu_N\|_1\longrightarrow0
 \quad(v=e_1+e_2,\ e_3,\ldots,e_\ell).
\end{equation}
On each system,
\[
 J\quad\Longleftrightarrow\quad P\text{ and }\dw .
\]
Moreover $a\in\cE_\ell$ if and only if $a_2-a_1\in\cW$. Every failure under \eqref{eq:diag} can therefore be witnessed with all transformations equal. The class $\cW$ is $\bp$-complete even on nonnegative sequences tending to infinity.
\end{main}

For pairs only the simultaneous shift $(1,1)$ occurs in \eqref{eq:diag}. The conclusion considerably simplifies the two competing requirements. The dependence between the first time and the difference can be arbitrary subject to the translation condition.

Let $h\colon\N\to\N_0$ satisfy $h(n)=o(n)$. Put
\[
 \cC_h=\{a\in\mathscr S_2:\ a_i\text{ strictly increasing},
             \ n\le a_i(n)\le n+h(n)\text{ for }i=1,2\}.
\]
This is a compact space. No monotonicity is imposed on $h$. An integer sequence $d$ escapes finite sets in density if
\begin{equation}\label{eq:escape}
 \frac1N\#\{n\le N: |d(n)|\le b\}\longrightarrow0
                  \qquad\text{for every } b\in\N_0.
\end{equation}

\begin{main}[The logarithmic threshold]\label{thm:window}
The following trichotomy holds, also in the closed subspace requiring each increment of each sequence to be $1$ or $2$.
\begin{enumerate}
\item If $h$ does not tend to infinity, every pair in $\cC_h$ belongs to $\cE_2$.
\item Suppose $h(n)\to\infty$ and $\liminf_{n\to\infty} h(n)/\log n<\infty$. Then $a\in\cC_h$ belongs to $\cE_2$ precisely when $a_2-a_1$ fails \eqref{eq:escape}. The class in this window is $\bs$-complete.
\item If $h(n)/\log n\to\infty$, the class in this window is $\bp$-complete. Hardness holds even on a compact family where $a_2-a_1$ tends to positive infinity.
\end{enumerate}
\end{main}

Here $\bs$ consists of countable unions of countable intersections of open sets. The middle case includes windows that are much larger than logarithmic along a subsequence. A bound at infinitely many scales suffices. In contrast, $h(n)=\lceil\log(n+2)\log\log(n+3)\rceil$ already permits the full coanalytic complexity.

\begin{main}[How many systems are needed?]\label{thm:cardinal}
For $\ell\ge2$ the least cardinality of a family of fixed standard systems whose tests characterize $\cE_\ell$ is the continuum. This holds in every envelope in Theorem~\ref{thm:class} and on each window in part~3 of Theorem~\ref{thm:window} for pairs. In each case there is a compact set homeomorphic to Cantor space consisting entirely of failures, such that every fixed standard system detects only countably many of them. Each failure in this set has a witness using one weakly mixing Gaussian shift in every slot.
\end{main}

A fixed system includes its transformations. Theorem~\ref{thm:detection} below gives an exact description of the sets of trees that any one system can detect, using two countable sets of branches. The symbolic model, by contrast, allows the invariant law of the shifts to vary.

\subsection{Background and scope}

The question \eqref{eq:class} is Problem~17 in Kuca's survey \cite[Section~4]{Kuca}, which traces the question to Donoso, Koutsogiannis and Sun \cite{DKS}. The product and difference conditions originate in the theory of linear iterates of commuting transformations developed by Berend and Bergelson \cite{BB}. Bergelson, Leibman and Son \cite[Theorem~0.4]{BLS} established the criterion for generalized linear functions. The polynomial results of Frantzikinakis and Kuca \cite{FK1,FK2} give the equivalence for integer polynomials. See \cite[Theorem~4.4]{Kuca} for the relation among these results.

Donoso, Koutsogiannis, Kuca, Sun and Tsinas \cite{DKKST} prove the sufficiency of $P$ and $D$ for Hardy sequences of polynomial growth. They also give a counterexample to necessity. Their Theorem~1.10 and Proposition~8.6 treat the pair
\[
     n,\qquad n+\lfloor\log_2 n\rfloor .
\]
For this pair they prove the equivalence with $P$ and $\dw$. Their proof involves the factor on which the two actions agree. Theorem~\ref{thm:diagonal} uses this factor too. It gives the weak-difference equivalence for arbitrary laws satisfying \eqref{eq:diag}, by an estimate on finite sums of product functions. The logarithmic example itself and the weak versus strong distinction are already present in \cite{DKKST}.

Coverdale's preprint \cite[Theorem~A and Section~3.4]{Coverdale} studies joint ergodicity on all individually ergodic systems and also gives a sufficient class for \eqref{eq:class} under an absolute continuity condition. We impose no such condition. Our proofs are independent of those results. We obtain a character criterion for universal joint ergodicity in the special setting of \eqref{eq:diag} as a consequence of the diagonal argument.

The descriptive aspect has precedents in the study of complexity of classes of transformations. Kechris and Lyons \cite{KL} defined ordinal ranks on measures annihilating thin sets. The work of Kaufman and Kechris on mild mixing \cite{Kaufman,KechrisActions} concerns a coanalytic class in a space of actions. Gaussian processes already occur in that setting. In the present problem the varying object is the sampling tuple. For one fixed standard action, even with all bounded test functions allowed, the property is Borel. Our lower bound must account for variation in both the times and the spectral measure of a witnessing system.

Our answer to Problem~17 is a characterization by well-foundedness with an optimal descriptive complexity bound. For specific arithmetic families one can still seek a more direct description. In particular the theorem makes no claim that all generalized polynomial tuples satisfy the equivalence. The weak-difference theorem applies under \eqref{eq:diag} and leaves unrestricted Hardy-field variants outside its scope.

\subsection{Organization and main ideas}

There are two tree constructions, in opposite directions. Given times, Sections~\ref{sec:symbolic} and~\ref{sec:torus} build a tree searching for a system on which the proposed tests disagree. Its branches encode failure times and the tails on which the successful tests are accurate. Node membership needs only rational arithmetic and a finite coloring. A compactness argument turns an infinite path into a single law. Section~\ref{sec:descriptive} proves the upper bound and rank assertions.

Going in the other direction, given a tree, Sections~\ref{sec:grid}--\ref{sec:gaussian} build distributions of a difference. A well-founded tree gives pointwise Fourier cancellation away from the trivial character. An infinite branch gives a continuous probability measure on which the transforms oscillate with nonvanishing norm. Signs placed at successive depths yield weak cancellation even after taking independent sums of frequencies. This last feature lets us use an actual Gaussian shift, with its full space of observables.

The bridge between the two constructions is the diagonal theorem in Sections~\ref{sec:diagonal} and~\ref{sec:common}. It permits us to realize a distribution of differences without imposing independence between the two times. Section~\ref{sec:lists} first gives a realization where repeated rows are allowed. Sections~\ref{sec:plateau}--\ref{sec:cycles} treat increasing pairs. In the latter setting each change of the difference costs at least one unit of excess over the identity. Geometric intervals explain the appearance of $\log n$.

Finally, Section~\ref{sec:witnesses} separates the spectra required by different branches. Section~\ref{sec:recover} studies how much of a branch can be recovered from an arbitrary witnessing law. The results concern ordinary initial-segment Ces\`aro averages throughout.

\section{Symbolic witnesses}\label{sec:symbolic}

We begin by separating two issues in the upper bound. A negative assertion about convergence needs a distinguished test function. A positive assertion on the same system requires all test functions. The symbolic model must preserve both features simultaneously.

\subsection{Reduction to indicators}

For a fixed system and time $N$, denote the joint average by $J_N(f_1,\ldots,f_\ell)$, the product average by $P_N$, and the difference average in the order $(i,j)$ by $D_{ij,N}$. The following estimates will also apply to any finite convex combination of time rows.

\begin{lemma}\label{lem:dense}
It suffices in $J$ to use tuples of indicators, in $P$ to use indicators of measurable rectangles, and in each $D_{ij}$ to use indicators. In each instance the sets can be restricted to any algebra generating the sigma field modulo null sets.
\end{lemma}
\begin{proof}
Suppose $|f_i|,|g_i|\le M$ with $M\ge1$. Replace the slots one at a time. Multiplication by the other functions has norm at most $M^{\ell-1}$ on $L^2$, and each translate is an isometry. Thus
\[
 \|J_N(f_1,\ldots,f_\ell)-J_N(g_1,\ldots,g_\ell)\|_2
       \le M^{\ell-1}\sum_{i=1}^\ell\|f_i-g_i\|_2 .
\]
The target changes by at most the same quantity, since the underlying measure is a probability. For simple functions on the algebra, convergence follows by multilinearity from the indicator case.

For clarity, a bounded function admits simple approximations on the algebra with a common bound. The closed span of its indicators is $L^2$, by the monotone class theorem. Approximate by a finite linear combination, take the finite partition generated by the participating sets and project the original function onto this partition. This can only improve the $L^2$ error and preserves the bound on the absolute value. The two estimates now give $J$ on all bounded inputs.

In the product space, the span of rectangle indicators is dense by the same argument applied to the algebra of finite unions of rectangles. In both the product and difference assertions, the finite averages and the constants projection are contractions. An error on the input thus costs at most twice its $L^2$ norm in the convergence assertion.
\end{proof}

A consequence used later is that any failure of strong convergence on $L^2$ is visible on bounded functions. For example, if for some centered $f$ the norm of the average has limsup at least $c>0$, then replacing $f$ by a bounded $g$ within $c/4$ in $L^2$ leaves error with limsup at least $c/2$ relative to the new target.

\subsection{A shift independent of the times}

Put
\[
 \mathcal B=\{0,1\}^{\ell},\qquad
 \Omega=\mathcal B^{\Z^\ell},\qquad
 (S_i\omega)(u)=\omega(u+e_i).
\]
The functions $b_i(\omega)=\omega(0)_i$ read the origin. Equip $\Omega$ with the product topology, and let $\mathscr M$ be the space of shift-invariant Borel probability measures on it. This is a compact metrizable space for weak convergence. Indeed $\Omega$ is compact metrizable and the invariance equations are closed, since the shifts are continuous.

By a cylinder we mean any event determined by finitely many sites, including arbitrary unions of patterns on a common finite set. The algebra of cylinders is countable and consists of clopen sets. It generates the Borel sets. We complete the probability space when needed, which leaves $L^2$ unchanged.

Write $B$ for the conjunction of $P$ and $D$. For either of the two implications $A\Rightarrow C$ between $J$ and $B$, there are finitely many types of tests in the consequent. Choose one, specifying the ordered pair as well for a difference. Its \emph{distinguished input} is
\[
 \begin{array}{c|c}
 \text{type}&\text{input}\\ \hline
 J & (b_1,\ldots,b_\ell)\\
 P & b_1\otimes\cdots\otimes b_\ell\\
 D_{ij} & b_1 .
 \end{array}
\]
The origin track in the last line need have no relation to $i$ or $j$.

\begin{proposition}\label{prop:symbolic}
A tuple lies outside $\cE_\ell$ precisely when there are a choice of implication, a type in its consequent, and a law $\nu\in\mathscr M$ such that $A$ holds on the shift with law $\nu$ and the distinguished test fails to converge to its target.
\end{proposition}
\begin{proof}
The shift is itself a standard system, which gives one direction. Conversely, on a system where $A$ holds and $C$ fails, choose an indicator witness by Lemma~\ref{lem:dense}. Denote the indicators by $f_1,\ldots,f_\ell$, placing a single one first and padding by zeros in the difference case. The map
\begin{equation}\label{eq:name}
  \pi(x)(u)_i=f_i(T_1^{u_1}\cdots T_\ell^{u_\ell}x)
\end{equation}
is measurable. Commutation implies $\pi(T_i x)=S_i\pi(x)$ almost everywhere. Only countably many equalities occur, so they hold on one common conull set, which can be made invariant by intersecting all its group translates.

The image law $\nu=\pi_*\rho$ belongs to $\mathscr M$. Pullback is an isometry on $L^2$, preserves integrals and intertwines the actions. The analogous assertion on the product uses $\pi^{\times\ell}$ and the image law $\nu^{\otimes\ell}$. The successful condition therefore descends. Since $\pi^*b_i=f_i$ almost everywhere, every error of the chosen failing test is unchanged as well.
\end{proof}

This factor argument also allows quantification over arbitrary probability spaces for which the actions are given by commuting invertible maps. A counterexample there gives one in the standard symbolic model. The number of tracks does not grow with the number of successful tests to be verified.

\subsection{The finite error polynomials}

For indicators in one of the tests, write $G_N$ for the finite average as a function and $c$ for its prescribed constant. Define
\begin{equation}\label{eq:err}
 \operatorname{err}_N=\|G_N-c\|_2^2
    =\E G_N^2-2c\,\E G_N+c^2 .
\end{equation}
Here and below the expectation in $P$ is taken on independent copies. As a sample computation, for $J$ with cylinders $C_i$ put
\[
   F_n=\bigcap_{i=1}^\ell S_i^{-a_i(n)} C_i .
\]
Then $c=\prod_i\nu(C_i)$ and
\[
    \E G_N^2=\frac1{N^2}\sum_{m,n\le N}\nu(F_m\cap F_n).
\]
In the corresponding product calculation the summands become
\[
    \prod_{i=1}^\ell
         \nu(S_i^{-a_i(m)} C_i\cap S_i^{-a_i(n)} C_i).
\]
The intersection inside a single probability and multiplication across independent copies play different roles. In a difference test the translate of the input cylinder uses the vector $a_i(n)e_i-a_j(n)e_j$.

For any finite list of errors at fixed times, record all cylinder probabilities appearing on the single space in these expansions, including those in the targets. Every error is a polynomial in this list, with rational coefficients.

\begin{lemma}\label{lem:poly}
If all the listed probabilities change by at most $\delta$, staying in $[0,1]$, every error in the list changes by at most $8\ell\delta$.
\end{lemma}
\begin{proof}
Each of $\E G_N^2$, $c\,\E G_N$ and $c^2$ is a convex combination of products of at most $2\ell$ probabilities. In such a product, varying one entry changes the value by at most the variation of that entry. Telescope and then apply the absolute coefficients $1,2,1$ in \eqref{eq:err}.
\end{proof}

For fixed times, the error is continuous in $\nu$ because cylinders are clopen. It is also continuous jointly in $(a,\nu)$, since the sites used in the calculation are fixed once an initial segment of $a$ is fixed. In particular the shift-law witnesses in Proposition~\ref{prop:symbolic} form a Borel relation with the times. We next eliminate the law from each finite stage of the search.

\section{A tree of periodic colorings}\label{sec:torus}

A finite test will require a single coloring on a torus of prescribed side. The coloring can depend on how far along a branch we have looked. We first prove that one torus always suffices to approximate any fixed law on a finite list of observations, including laws with several ergodic components.

\subsection{A uniform finite model}

Let $\mathcal L$ be a list of $H$ cylinders. Choose an integer $R\ge0$ such that their defining sites lie in $[-R,R]^\ell$. Given $0<\delta<1$, set
\begin{equation}\label{eq:KL}
 L=\left\lfloor\frac{4\ell R}{\delta}\right\rfloor+1,
 \qquad
 K=\min\{k\in\N:k^\ell>4(H+1)/\delta\}.
\end{equation}
A coloring on $(\Z/(KL)\Z)^\ell$ with alphabet $\mathcal B$ gives an element of $\Omega$ by periodic extension. Its periodic law is the distribution of the extension seen from a uniformly chosen site of the torus.

\begin{lemma}\label{lem:periodic}
For every $\nu\in\mathscr M$ there is such a coloring whose periodic law $\nu'$ satisfies
\[
    |\nu'(C)-\nu(C)|<\delta\qquad(C\in\mathcal L).
\]
\end{lemma}
\begin{proof}
Take all possible colorings of a block $[0,L-1]^\ell\cap\Z^\ell$. To each associate its vector in $[0,1]^H$ of frequencies of the listed events as observed at the interior sites
\[
        I=[R,L-1-R]^\ell\cap\Z^\ell.
\]
These sites form a nonempty set by \eqref{eq:KL}, including when $R=0$. Each observation stays within the block. If a random block is cut from a point of law $\nu$, the expected frequency of $C$ is $\nu(C)$ by invariance at every interior site.

Thus the desired vector is a convex combination of finitely many block vectors. We may keep at most $H+1$ of them. Indeed, if the vectors with positive weights are $v_1,\ldots,v_m$ with $m>H+1$, take a nonzero linear dependence among $(1,v_i)$ in $\R^{H+1}$. Moving the weights along this dependence leaves their sum and the vector unchanged. Stop when the first positive weight becomes zero and repeat.

Round the remaining weights down to multiples of $K^{-\ell}$ and put all missing mass into one of them. The sum of absolute changes is at most $2(H+1)/K^\ell$. Tile the torus by $K^\ell$ blocks with the indicated multiplicities. Conditional on the sample site lying in one of the interiors, the frequency vector is exactly the rounded convex combination. The fraction of sites excluded by conditioning is at most $2\ell R/L$, by taking the union over coordinates. Since the entries are between zero and one, the total error in each coordinate is bounded by
\[
         \frac{2(H+1)}{K^\ell}+\frac{2\ell R}{L}<\delta .
\]
\end{proof}

For example, the equal mixture of the all-zero and all-one configurations has one-site density $1/2$ on each track and zero probability of a change between adjacent sites. Large constant blocks of the two kinds match both statistics to arbitrary accuracy. This example also explains why one cannot simply ask for a typical block of the original law. Every such block here has one-site density zero or one.

\subsection{The tree}

Start at a root. Its children encode the following data.
\begin{enumerate}
\item An implication $A\Rightarrow C$, either $J\Rightarrow B$ or $B\Rightarrow J$.
\item A distinguished test from $C$ as in Proposition~\ref{prop:symbolic}.
\item A rational $0<\epsilon<1$.
\end{enumerate}
For each possible antecedent $A$, fix an enumeration of all its tests on cylinder indicators, using rectangles for a product and all required ordered pairs for differences. Such enumerations can be specified by listing finite boxes, subsets of the corresponding pattern sets, and test types in order of increasing box size. Repetitions cause no problem. Call the enumerated tests the success tests.

Below the child, a candidate node is an increasing list of positive integers $(N_1,\ldots,N_m)$. It belongs to the tree if each nonempty prefix passes the rule below. For a prefix of length $r$, require one periodic law for which
\begin{align}
 &\text{the distinguished error at }N_i\text{ is at least }\epsilon
              &&(1\le i\le r), \label{eq:dist}\\
 &\text{success error }s\text{ at }N\text{ is at most }1/j
              &&\begin{aligned}
                    &(1\le s\le j\le r,\\[-2pt]
                    &\hspace{9pt}N_j\le N\le N_r).
                \end{aligned}\label{eq:success}
\end{align}
All errors are squared errors. To determine the torus for this rule, list the single-copy cylinder probabilities from \eqref{eq:err} for exactly the indicated tests and times. Take $H$ to be the list size and $R$ the maximum absolute coordinate of the sites, with $R=0$ for a list with no sites. Use \eqref{eq:KL} with
\begin{equation}\label{eq:delta}
                 \delta=\frac{\min(\epsilon,1/r)}{32\ell}.
\end{equation}
All entries of the periodic law needed here are rational frequencies. The side depends only on the data of the prefix and the first $N_r$ rows.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.38cm,y=.68cm, font=\small]
\foreach \x/\n in {1/1,3/2,5/3,7/4}{
  \draw[ink!35] (\x,0)--(\x,4.45);
  \node[above,ink] at (\x,4.5) {$N_{\n}$};
  \fill[rust] (\x,4.2) circle(2pt);
}
\foreach \j/\x/\y in {1/1/3.2,2/3/2.2,3/5/1.2,4/7/.2}{
  \draw[sea,line width=2pt] (\x,\y)--(7,\y);
  \fill[sea] (\x,\y) circle(2pt);
  \node[anchor=east] at (.86,\y) {$j=\j$};
}
\end{tikzpicture}
\caption{Tests for a prefix of length four. The distinguished test fails at the four marked times. Line $j$ requires the first $j$ success tests to be accurate to $1/j$ at every integer on the line. A single coloring must meet all the requirements shown.}
\label{fig:prefix}
\end{figure}

Let $\cT(a)$ be the resulting tree, using any fixed effective coding of the choices by natural numbers. Requiring the rule at all prefixes ensures that this really is a tree even though enlarging the test list changes the torus. Requiring all intermediate integers in \eqref{eq:success} will ensure convergence of the success tests along the full sequence.

\subsection{Passage between a branch and a system}

\begin{theorem}\label{thm:tree}
A tuple $a$ fails \eqref{eq:class} if and only if $\cT(a)$ has an infinite branch.
\end{theorem}
\begin{proof}
Suppose first that $a$ fails. Choose the shift law and distinguished test in Proposition~\ref{prop:symbolic}. Some rational $\epsilon\in(0,1)$ has the property that the distinguished error is at least $2\epsilon$ at infinitely many times. For each $j$ choose $N_j$ at such a time, strictly after the preceding choices, and so late that the first $j$ success tests have errors at most $1/(2j)$ for all $N\ge N_j$. This is possible because $A$ holds.

Fix $r$. Apply Lemma~\ref{lem:periodic} with \eqref{eq:delta}. By Lemma~\ref{lem:poly} the change of every relevant squared error is bounded by $\min(\epsilon,1/r)/4$. The distinguished errors therefore satisfy \eqref{eq:dist}. For $j\le r$ the success errors in question are at most
\[
                 \frac1{2j}+\frac1{4r}\le\frac1j .
\]
Every prefix passes. This proves existence of a branch.

Conversely take a branch and for each prefix length $r$ choose a periodic law meeting its requirements. A subsequence of these laws converges weakly to some $\nu\in\mathscr M$. For each fixed $i$, \eqref{eq:dist} holds at $N_i$ for every sufficiently long prefix, so it holds in the limit by continuity.

Fix a success index $s$. For each $j\ge s$ and each fixed integer $N\ge N_j$, all sufficiently long prefixes have $N_r\ge N$ and satisfy the required bound at $N$. It follows for the limit law that
\[
   \sup_{N\ge N_j}\operatorname{err}_{s,N}(\nu)\le\frac1j
                    \qquad(j\ge s).
\]
The limit law satisfies every success condition by Lemma~\ref{lem:dense}. The distinguished test fails since the times $N_i$ tend to infinity. This is a counterexample to the chosen implication.
\end{proof}

The finite models approximate the errors only at finitely many times each. In particular, no assertion about infinite-time behavior on periodic systems is needed. In Section~\ref{sec:witnesses} we will see why testing the equivalence itself on periodic systems cannot replace the tree.

\section{Descriptive upper bounds and ranks}\label{sec:descriptive}

\subsection{Pointclasses and reductions}

For use in the sequel let $\mathcal N=\N_0^\N$ be Baire space. We use the standard characterization of analytic subsets of a Polish space $Y$ as projections of closed subsets of $Y\times\mathcal N$. A coanalytic set is the complement of an analytic set. Standard background is in \cite[Sections~14 and~27]{Kechris}. We give the reductions needed here.

Analytic sets are closed under countable unions and countable intersections. In the union, record which closed witness relation is to be used by the first integer of a witness. In the intersection use a sequence of witnesses, interleaving their entries by a bijection between $\N^2$ and $\N$. In each case the combined relation is closed. Closed sets and open sets are analytic, since open sets in a metric space are countable unions of closed sets. The class of sets which, together with their complements, are analytic is therefore a sigma field containing the open sets. In particular every Borel set is analytic and coanalytic.

The projection of a Borel relation between two Polish spaces is analytic. One way to see the only additional coding needed is to realize a nonempty Polish witness space as a continuous image of $\mathcal N$. Cover it by a countable family of nonempty closed sets of diameter at most one for a complete metric. Cover each of them in turn by nonempty closed subsets of diameter at most $1/2$, and continue, repeating sets when a finite cover suffices. A sequence of choices gives one point of the nested intersection by completeness. This continuous map is onto. Pull the Borel relation back along it, use a closed witness relation for the pullback and interleave the two Baire coordinates.

The space $\Tr$ of trees on $\N_0$ containing the empty word is a closed subspace of the product of two-point spaces indexed by finite words. It is compact. A branch of $T$ is an $x\in\mathcal N$ with $x\restr m\in T$ at each depth $m$. Its existence is analytic in $T$ because the relation with $x$ is closed.

\begin{lemma}\label{lem:wf}
$\WF\subset\Tr$ is complete coanalytic under continuous reductions from zero-dimensional Polish spaces. It is not Borel.
\end{lemma}
\begin{proof}
Suppose $Y$ is zero-dimensional Polish and $A\subseteq Y$ coanalytic. Write its complement as the projection of a closed set $F\subseteq Y\times\mathcal N$. For each $m\ge1$ take a countable clopen partition of $Y$ into pieces of diameter at most $2^{-m}$, refining the preceding partition. Such partitions follow by disjointizing countable clopen covers by small sets, subtracting the earlier finitely many sets from each successive one. Write $V_m(y)$ for the piece containing $y$.

Include the root in $T_y$. Include a word $s$ of length $m\ge1$ if
\[
          F\cap(V_m(y)\times[s])\ne\varnothing ,
\]
where $[s]$ is the set of extensions of $s$ in $\mathcal N$. The trees vary continuously since each bit is constant on a clopen partition. A point $(y,x)\in F$ gives a branch. Conversely the points witnessing membership along a branch converge to $(y,x)$ for that branch $x$, so closedness puts it in $F$. Thus $y\in A$ exactly when $T_y\in\WF$.

For completeness, enumerate pairs of words of the same positive length. The set $U\subseteq\mathcal N\times\mathcal N$ of pairs $(p,x)$ for which there is a $z\in\mathcal N$ with
\[
    p(\operatorname{index}(x\restr m,z\restr m))>0
                  \qquad\text{for all }m\ge1
\]
is analytic. Its sections include every analytic subset of $\mathcal N$, by marking precisely the pairs of prefixes meeting a given closed witness relation. The set $\{x:(x,x)\notin U\}$ is coanalytic and cannot be a section of $U$, by evaluating at its own proposed parameter. It is therefore non-Borel. Reducing it to $\WF$ proves the claim.
\end{proof}

\subsection{Effectivity and ranks of the test trees}

A membership bit of $\cT(a)$ is locally constant. In fact the number of terms of $a$ needed to determine it has a bound specified by the node before $a$ is given. For the root and its children this bound is zero. For a well-formed nonempty time list the last time suffices. The periodic law test can be made by finite enumeration and rational comparisons. Hence the map is effective for ordinary integer coding. Theorem~\ref{thm:tree} gives the lightface $\Pi^1_1$ upper bound by the effectively closed branch relation.

For a well-founded tree the rank of a node is
\[
   \rk(s)=\sup\{\rk(s^\frown i)+1:s^\frown i\text{ is in the tree}\},
\]
with empty supremum zero. The rank of the tree is that of the root. It is countable since the tree is countable.

\begin{proposition}\label{prop:bounded}
For any analytic $\mathcal A\subseteq\cE_\ell$ there exists a countable ordinal $\gamma$ such that $\rk(\cT(a))<\gamma$ for every $a\in\mathcal A$. For each fixed countable $\gamma$, the set of all $a$ for which $\cT(a)$ is well founded of rank below $\gamma$ is Borel.
\end{proposition}
\begin{proof}
For nonempty $\mathcal A$, choose a closed $F\subseteq\mathscr S_\ell\times\mathcal N$ projecting onto it. Form a countable tree of triples. At depth $m$ include
\[
 (a\restr m,u\restr m,s)
 \quad\text{whenever}\quad
 (a,u)\in F,\quad |s|=m,\quad s\in\cT(a).
\]
Here some witness $(a,u)$ extending the first two words suffices. The order is simultaneous extension. If this tree had a branch, witnesses at increasing depths would converge to the pair $(a,u)$ read from the first two coordinates of the branch. Since $F$ is closed this pair lies in $F$. For any fixed depth, membership of the third word in the corresponding test tree persists at all greater depths by the prefix condition. It thus passes to $\cT(a)$ by continuity. This gives a branch there, contradicting $a\in\mathcal A$.

For each $(a,u)\in F$, adjoining the two fixed prefixes to every node embeds $\cT(a)$ into the triple tree, preserving immediate extensions. Induction on rank bounds its root rank by that of the triple tree. Take the successor as $\gamma$. The case of an empty family is immediate.

For the Borel assertion mark no nodes at stage zero. At a successor stage mark each present node all of whose present children were marked by the previous stage. At a limit take the union. At every countable stage, membership in the marked set for a fixed node is a Borel condition by countable operations. Induction shows that the nodes marked by stage $\gamma$ are exactly those with well-founded subtree of rank below $\gamma$. Apply this to the root.
\end{proof}

Thus on any Borel parameter family, Borelness of the classification within the family is equivalent to a common countable bound on the ranks of its successful trees. This gives a precise meaning to unboundedness of the depth of the test. Arbitrarily large finite depth alone would imply no such conclusion.

\section{A diagonal translation principle}\label{sec:diagonal}

For the next two sections let $\mu_N$ be arbitrary finitely supported probability laws on $\Z^\ell$. Every occurrence of the initial-segment average in the three tests is replaced by expectation with respect to $\mu_N$. In particular the product test uses the same random row across all slots. Assume \eqref{eq:diag}. We prove that $J$ is equivalent on each system to the conjunction of $P$ and $\dw$.

\subsection{Consequences of translation invariance}

For a function $F$ from $\Z^\ell$ into a normed space with $\sup_t\|F(t)\|\le C$, one has
\begin{equation}\label{eq:translation}
 \left\|\E_{\mu_N}F(t+hv)-\E_{\mu_N}F(t)\right\|
 \le C |h|\,\|\tau_v\mu_N-\mu_N\|_1
 \qquad(h\in\Z).
\end{equation}
Indeed compare the mass functions at each argument, and telescope the translation by $hv$. The bound is uniform over all such $F$. The order in which the two parameters tend to infinity matters. We will take $N$ to infinity for fixed $h$ or a fixed finite range of $h$.

Here is the operator form used several times. Let $V(t)$ be a unitary representation of $\Z^\ell$ on a Hilbert space and put $A_N=\E_{\mu_N}V(t)$. If the laws are asymptotically invariant in direction $v$, then
\begin{equation}\label{eq:range}
      A_N f\longrightarrow0\qquad
      (f\perp\Fix(V(v))).
\end{equation}
In fact \eqref{eq:translation} gives
$\|A_N(I-V(v))\|\to0$ in operator norm. The range of $I-V(v)$ is dense in the indicated orthogonal complement, since the kernel of $I-V(v)^*$ is precisely $\Fix(V(v))$. Now use $\|A_N\|\le1$. This argument with ordinary interval averages also proves the mean ergodic theorem for a unitary operator. On its fixed subspace those averages are the identity.

A general observation, independent of \eqref{eq:diag}, is
\begin{equation}\label{eq:necess}
                  J\quad\Longrightarrow\quad\dw .
\end{equation}
For bounded $f,g$, using the inner product linear in the first variable,
\[
 \ip{T_i^{t_i}T_j^{-t_j} f}{g}
    =\int (T_i^{t_i}f)(T_j^{t_j}\overline g)\,d\rho .
\]
Commutation is used here. Take expectations and apply $J$ with all remaining functions one. Density and contractivity extend the resulting convergence to $L^2$ inputs. This implication was one motivation for studying a weak difference condition in \cite[Section~8]{DKKST}.

\subsection{Removing extra coordinates}

\begin{lemma}\label{lem:removal}
Suppose all $T_i$ are ergodic and \eqref{eq:diag} holds. For the joint and product tests one may pass to the marginal on the first two coordinates, using only $T_1,T_2$. All differences involving any coordinate $i\ge3$ converge strongly to constants.
\end{lemma}
\begin{proof}
Necessity for the first two slots follows by padding the other slots with ones. Fix bounded inputs $f_i$. In a slot $i\ge3$ replace $f_i$ by
\[
       f_{i,H}=\frac1H\sum_{h=1}^H T_i^h f_i .
\]
For fixed $H$ the change of the joint average tends to zero in $L^2$ by \eqref{eq:translation} in direction $e_i$. Replacing $f_{i,H}$ in turn by $\int f_i\,d\rho$ costs at most
\[
    \prod_{k\ne i}\|f_k\|_\infty\,
       \left\|f_{i,H}-\int f_i\,d\rho\right\|_2
\]
for every $N$. This tends to zero with $H$ by ergodicity. Repeat for the other extra slots. For the product test on simple tensors the same argument holds with the other norms in $L^2$. Conclude by density and contraction.

For a difference involving slot $i$, apply \eqref{eq:range} in direction $e_i$ to its unitary representation. The fixed space of the resulting $T_i$ or $T_i^{-1}$ is the constants, where the action is trivial.
\end{proof}

If any transformation fails ergodicity, both $J$ and $P$ fail, so their proposed equivalence with the added weak tests holds. For its proof we may now work just with an ergodic pair. Write $S=T_1$, $T=T_2$ and $(u,v)=(t_1,t_2)$, and retain the notation $\mu_N$ for the marginal. All expectations in $(u,v)$ in this section use this law. Put
\[
 \lambda_N(d)=\sum_{v-u=d}\mu_N(u,v),\qquad
 \widehat\lambda_N(\alpha)=\sum_d\lambda_N(d)\ee(d\alpha),
 \qquad \ee(y)=\exp(2\pi i y),
\]
where $\alpha\in\T=\R/\Z$.

\subsection{The product projection}

For a unitary $U$ and a vector $f$ write $\sigma_f^U$ for its finite positive spectral measure on $\T$. Thus
\[
 \ip{U^m f}{f}=\int_\T \ee(m\alpha)\,d\sigma_f^U(\alpha),\qquad
 \sigma_f^U(\T)=\|f\|^2 .
\]
We use the spectral theorem for a unitary operator, in particular that a mass at $\alpha$ is the squared norm of the projection onto the $\ee(\alpha)$-eigenspace. For a finitely supported probability $\lambda$,
\begin{equation}\label{eq:spectral}
 \left\|\sum_d\lambda(d)U^df\right\|^2
       =\int_\T |\widehat\lambda(\alpha)|^2\,d\sigma_f^U(\alpha).
\end{equation}
This last identity follows by expanding the square. When $U$ is an ergodic transformation and $f$ is centered, $\sigma_f^U(\{0\})=0$. Eigenfunctions of an ergodic transformation have constant absolute value, because that absolute value is invariant.

Put $W=S\otimes T$ on $L^2(\rho\otimes\rho)$, and let $Q$ project onto $\Fix(W)$. The product averages
\[
         P_N=\E_{u,v} S^u\otimes T^v
\]
tend strongly to zero on $\Fix(W)^\perp$ by \eqref{eq:range}. We describe the remaining space explicitly.

\begin{lemma}\label{lem:reciprocal}
The space $\Fix(W)$ is the closed linear span of tensors $f\otimes g$ with
\[
          Sf=\ee(-\alpha)f,\qquad Tg=\ee(\alpha)g
\]
for some $\alpha\in\T$. In particular $P$ is equivalent to
\begin{equation}\label{eq:matched}
       \widehat\lambda_N(\alpha)\longrightarrow0
\end{equation}
at every nonzero $\alpha$ occurring in such a pair of nonzero eigenfunctions.
\end{lemma}
\begin{proof}
For arbitrary $f,g\in L^2(\rho)$ the mean ergodic theorem gives
\begin{align*}
 \|Q(f\otimes g)\|_2^2
 &=\lim_{H\to\infty}\int_{\T^2}
       \left|\frac1H\sum_{h=1}^H\ee(h(\beta+\alpha))\right|^2
          d\sigma_f^S(\beta)\,d\sigma_g^T(\alpha)\\
 &= (\sigma_f^S\times\sigma_g^T)\{(\beta,\alpha):\beta+\alpha=0\}.
\end{align*}
The first identity follows by expanding the square of the tensor average. The second is bounded convergence. By Fubini the last mass comes only from pairs of matched atoms. If $f_\beta,g_\alpha$ denote the respective eigenprojections, it equals
\[
                    \sum_\alpha\|f_{-\alpha}\|_2^2\|g_\alpha\|_2^2,
\]
with at most countably many nonzero terms. The tensors $f_{-\alpha}\otimes g_\alpha$ are orthogonal projections of $f\otimes g$ onto mutually orthogonal subspaces of $\Fix(W)$. Their squared norms exhaust the mass just computed. This proves the span assertion on simple tensors and hence by density on the entire space.

On a reciprocal eigenpair the product average multiplies the tensor by $\widehat\lambda_N(\alpha)$. At $\alpha=0$ both inputs are constant since $S$ and $T$ are ergodic. At any other $\alpha$ the tensor has mean zero. Use \eqref{eq:range} on the complementary space and density in the fixed space to finish.
\end{proof}

If $J$ holds, on the same nonzero-frequency eigenpair the joint average becomes $\widehat\lambda_N(\alpha)fg$. Both inputs have mean zero, while $|fg|$ is a positive constant for nonzero inputs. This forces \eqref{eq:matched}. Together with \eqref{eq:necess} we have proved the implication from $J$ to $P$ and $\dw$.

\subsection{A norm estimate for the joint average}

Multiplying factors after embedding $f\otimes g$ into $L^2(\rho\otimes\rho)$ amounts to evaluating along a diagonal, and the diagonal can have product measure zero. We use an estimate only after averaging the row and taking a limit.

For a finite sum $F=\sum_{i=1}^r f_i\otimes g_i$ of bounded tensors put
\[
       L_{u,v}F=\sum_{i=1}^r(S^u f_i)(T^v g_i),\qquad
       A_N F=\E_{u,v} L_{u,v}F .
\]
This defines a linear map on the algebraic tensor product. Indeed multiplication of bounded translates is bilinear on equivalence classes. Also this algebraic tensor product embeds injectively in the product $L^2$ space, by choosing orthonormal bases for the two finite spans involved in any given expression.

\begin{lemma}\label{lem:jointbound}
Under $\dw$ and simultaneous translation invariance in the sense of \eqref{eq:diag},
\[
              \limsup_N\|A_N F\|_2\le\|QF\|_2
\]
for every finite sum of bounded tensors.
\end{lemma}
\begin{proof}
First, weak convergence of the difference implies
\begin{equation}\label{eq:second}
            \E_{u,v}\|L_{u,v}G\|_2^2\longrightarrow\|G\|_2^2
\end{equation}
for every such sum $G$. Indeed for $G=\sum_i p_i\otimes q_i$ the left hand side is a finite sum of terms
\[
 \E_{u,v}\int S^u(p_i\overline{p_j})\,
                 T^v(q_i\overline{q_j})\,d\rho .
\]
The identity used in \eqref{eq:necess} gives as limit the product
$\ip{p_i}{p_j}\ip{q_i}{q_j}$. Summing gives \eqref{eq:second}.

Let $G_H=H^{-1}\sum_{h=1}^H W^h F$. It is still a finite sum of bounded tensors. For fixed $H$, \eqref{eq:translation} and the identity
$L_{u,v} W^h F=L_{u+h,v+h}F$
show $\|A_N F-A_N G_H\|_2\to0$. The needed bound on $\|L_{u,v}F\|_2$ is furnished by $\sum_i\|f_i\|_\infty\|g_i\|_\infty$, independently of $(u,v)$. By Jensen's inequality and \eqref{eq:second},
\[
   \limsup_N\|A_N F\|_2^2
   \le\lim_N\E_{u,v}\|L_{u,v}G_H\|_2^2
   =\|G_H\|_2^2 .
\]
Letting $H$ increase gives the assertion by the mean ergodic theorem for $W$.
\end{proof}

\begin{proposition}\label{prop:joint}
On each commuting system, condition \eqref{eq:diag} on the laws gives
\[
                J\quad\Longleftrightarrow\quad P\text{ and }\dw .
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:removal} and the preceding discussion it remains to prove sufficiency for an ergodic pair. Suppose $P$ and $\dw$ hold. For a finite sum $F$ as above subtract its integral, making it centered. Then $QF$ is centered too. For $\eta>0$ choose a finite sum $E$ of reciprocal eigenpairs at nonzero frequencies such that $\|QF-E\|_2<\eta$, by Lemma~\ref{lem:reciprocal}. Their factors are bounded. The same lemma and $P$ give $A_N E\to0$, since the product of each pair as functions is multiplied by the same scalar as their tensor.

Apply Lemma~\ref{lem:jointbound} to $F-E$. It gives
\[
   \limsup_N\|A_N F\|_2
      \le \|Q(F-E)\|_2=\|QF-E\|_2<\eta.
\]
The estimate for all $\eta$ proves convergence. Taking $F$ to be an elementary tensor minus its integral proves the required joint assertion.
\end{proof}

\section{Reduction to the common action}\label{sec:common}

The weak and strong difference tests in Proposition~\ref{prop:joint} can disagree only on a particular factor. We identify it and then characterize the universal equivalence by quantifying over one transformation.

\subsection{The invariant factor of the quotient transformation}

Retain the ergodic pair $S,T$ and its row law from the previous section. Write
\[
        V=S^{-1}T,\qquad
        \mathcal I=\{A:\rho(A\triangle V^{-1}A)=0\}
\]
where the invariant sigma field is understood modulo null sets. Its $L^2$ space is $\Fix(V)$. For example, the level sets of the real and imaginary parts of an invariant function are invariant modulo null sets. The space is reducing for both $S$ and $T$ by commutation.

The restrictions of $S$ and $T$ to $\mathcal I$ agree. Denote this common action by $R$. It is ergodic since an $R$-invariant event would be $S$-invariant in the full system. It admits a standard probability model. Indeed $L^2(\mathcal I)$ is separable. Choose a countable dense family among its indicators and take the sigma field generated by the corresponding events and all their $S$-translates. This agrees with $\mathcal I$ modulo null sets, by approximating each indicator in $L^2$ and taking an almost everywhere convergent subsequence. Reading the orbit names in a countable product of binary shifts gives the required model.

For the order $(2,1)$ the difference operator is
\[
          D_N=\E_{u,v}S^{-u}T^v.
\]
In direction $(1,1)$ the representation here acts by $V$. Thus \eqref{eq:range} gives strong convergence to zero on $L^2(\mathcal I)^\perp$. On $L^2(\mathcal I)$ we have exactly
\begin{equation}\label{eq:common}
               D_N=\sum_d\lambda_N(d)R^d .
\end{equation}
The reverse order uses the adjoint. This proves both weak and strong versions of the reduction, including when the common factor is trivial.

\begin{theorem}\label{thm:laws}
Under \eqref{eq:diag} for finitely supported probability laws, the following are equivalent.
\begin{enumerate}
\item On every commuting system $J$ is equivalent to $P$ and $D$ together.
\item The same holds on every system in which all slots use the same ergodic transformation.
\item For every ergodic invertible transformation $R$, the averages
\[
                    \sum_d\lambda_N(d)R^d
\]
converge strongly to $P_0$ whenever they converge weakly to $P_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
The first assertion implies the second by specialization. For the implication from the second to the third, take an ergodic $R$ satisfying the weak condition and use it in every slot. Lemma~\ref{lem:removal} handles the extra coordinates and \eqref{eq:common} gives the weak test on the first two. Moreover for any eigenfunction $g$ of $R$ at nonzero frequency $\alpha$, testing the weak convergence against $g$ gives
\[
      \widehat\lambda_N(\alpha)\|g\|_2^2\longrightarrow0 .
\]
This proves all the matched-frequency conditions of Lemma~\ref{lem:reciprocal}. We obtain $P$ and hence $J$ by Proposition~\ref{prop:joint}. The second assertion now gives $D$, which contains the required strong convergence.

Assume the third assertion. By Proposition~\ref{prop:joint}, $P$ and $D$ imply $J$ without further conditions. If $J$ holds, all the transformations are ergodic, and we have $P$ and $\dw$. For the first difference restrict to $L^2(\mathcal I)$. Apply the third assertion to \eqref{eq:common} and use the strong convergence on the orthogonal complement. This proves the strong difference test, also in reverse order by normality. The other differences have already been handled by Lemma~\ref{lem:removal}.
\end{proof}

For empirical laws $\lambda_N$ is the empirical distribution of the single sequence $d=a_2-a_1$. This proves the structural part of Theorem~\ref{thm:diagonal}.

\subsection{Two sufficient conditions and an exact global test}

\begin{corollary}\label{cor:global}
For laws satisfying \eqref{eq:diag}, joint ergodicity holds on every system of individually ergodic transformations if and only if
\begin{equation}\label{eq:character}
       \widehat\lambda_N(\alpha)\longrightarrow0
                  \quad\text{for every }\alpha\in\T\setminus\{0\}.
\end{equation}
When this condition holds, $P$ and $D$ also hold on all these systems.
\end{corollary}
\begin{proof}
If \eqref{eq:character} holds, use \eqref{eq:spectral} and dominated convergence on centered functions for the common action $R$. This gives $D$. The product test follows from Lemmas~\ref{lem:reciprocal} and~\ref{lem:removal}, and then $J$ follows by Proposition~\ref{prop:joint}.

Conversely, for any $\alpha\ne0$ let $R$ be rotation by $\alpha$ on the closed subgroup generated by $\alpha$ in $\T$, with normalized Haar measure. For rational $\alpha$ this is a cyclic permutation. For irrational $\alpha$ it is the ergodic circle rotation, as seen by testing Fourier coefficients of invariant functions. In either case the character $x\mapsto\ee(x)$ has mean zero and frequency $\alpha$. Use $R$ in all slots, with the conjugate character in slot one and the character in slot two. Joint ergodicity forces \eqref{eq:character} by direct substitution.
\end{proof}

For another sufficient condition for equivalence suppose the difference laws are tight on $\Z$, meaning
\[
       \lim_{b\to\infty}\sup_N\lambda_N\{|d|>b\}=0.
\]
Then every subsequence has a further subsequence converging in $\ell^1$ to a probability. Indeed take coordinatewise limits on a subsequence by compactness of $[0,1]$, then use the uniform tail bound to pass to $\ell^1$. For each fixed $R$ the associated operators converge in operator norm on this further subsequence. If the original weak limit is $P_0$, every such norm limit equals $P_0$. This forces norm convergence of the whole sequence. Theorem~\ref{thm:laws} proves equivalence. A bounded difference is a special case, even when its frequencies of occurrence have no limits.

The two sufficient conditions are disjoint. A probability law on $\Z$ has a continuous Fourier transform taking value one at zero. If the laws are tight, an $\ell^1$ subsequential limit therefore precludes \eqref{eq:character}. A positive answer for a given tuple can arise either from universal convergence on ergodic systems or from stringent requirements on where convergence is possible.

\begin{example}\label{ex:period}
Suppose that $\lambda_N$ tends in $\ell^1$ to the uniform law on $\{0,\ldots,m-1\}$, $m\ge2$. On a fixed system with ergodic slots the weak and strong tests on the common factor agree. They require $R^m=I$ there. Indeed if the average of $I,R,\ldots,R^{m-1}$ equals $P_0$, multiplication by $I-R$ gives $I-R^m=0$. Conversely if $R^m=I$, this average projects onto the $R$-invariant vectors, which are the constants. The product test still checks reciprocal eigenfrequencies of $S,T$, including those whose eigenfunctions are different on the two copies.
\end{example}

\subsection{Upper bound for a single sequence}

\begin{proposition}\label{prop:wupper}
The class $\cW$ is coanalytic in $\Z^\N$. So is the class $\cH$ of sequences whose empirical laws satisfy \eqref{eq:character}.
\end{proposition}
\begin{proof}
Failure of \eqref{eq:character} is witnessed by one $\alpha\ne0$ and a positive rational threshold exceeded in modulus infinitely often. This is a projection of a Borel condition.

If \eqref{eq:upgrade} fails on an ergodic system, a single indicator witnesses the failure of strong convergence by Lemma~\ref{lem:dense} in one slot. Record its orbit names in the binary shift $\{0,1\}^{\Z}$. The resulting invariant law is ergodic, weak convergence descends by isometric pullback, and the origin bit witnesses failure of strong convergence. For an invariant law on the shift, ergodicity is a Borel condition by requiring mean ergodicity to constants at ordinary consecutive times on all cylinder indicators. Weak convergence along $d$ uses pairs of cylinder indicators. These suffice by density and uniform contractivity. Strong failure on the origin bit likewise uses countably many inequalities involving finite cylinder probabilities. The set of witnessing pairs of sequences and laws is Borel, proving the assertion.
\end{proof}

The inclusion $\cH\subseteq\cW$ follows directly from \eqref{eq:spectral}. It is strict, since a constant integer sequence belongs to $\cW$ by tightness. The lower bound below reduces the same complete coanalytic set to both classes.

\section{Frequencies along a tree}\label{sec:grid}

We now build the lower bound. Its central object is a family of probabilities on the integers. Every tree will determine a sequence of these laws, one tree bit per law. Along well-founded trees every fixed nontrivial character averages to zero. An infinite branch instead yields a continuous measure on the circle on which weak cancellation coexists with large squared norm. This section constructs the common family of laws, before any tree is chosen.

\subsection{What the construction has to accomplish}

Suppose we simply make one high value of the transform near a frequency assigned to each node of a tree. If these frequencies approach a limit along a branch and the transform stays large at the limit, we obstruct strong convergence on a rotation. Such a rotation cannot witness a failure of \eqref{eq:upgrade}. Weak and strong convergence to constants coincide on systems spanned by eigenfunctions, by approximation with finite sums.

We need a whole set of frequencies for each branch. We give a second label, an infinite binary string, to a point of this set. At a node of depth $h$, the transform will take prescribed signs at the centers corresponding to the $2^h$ prefixes of the labels. The last bit chooses the sign, keeping the size fixed while making the signs invisible to functions of earlier bits. This allows the spectral measure associated to the branch to have no atoms.

Positivity requires care. We will prescribe the transform using a product of nonnegative factors in the time variable. Expanding this product introduces additional frequencies at signed sums of the centers. The size of a coefficient decays with the number of terms. Large coefficients therefore involve only boundedly many centers. This is what lets us control a poorly converging subsequence even at nodes of unbounded depth.

\subsection{Nested dyadic grids}

Enumerate the nonempty finite words over $\N_0$ as
$s_1,s_2,\ldots$ with every proper nonempty prefix before its extensions. For example, sort by the sum of the length and the entries, then lexicographically within each finite group. Let
\[
           h_j=|s_j|,\qquad b_j^*=2^{h_j}.
\]
At node $j$ there is one digit position for each $b\in\{0,1\}^{h_j}$. In lexicographic order, if $b$ has index $i$ counting from one, set
\begin{align}
  L_0&=0,\qquad p_{j,b}=5L_{j-1}+j+8+3i, \notag\\
  L_j&=\max_b p_{j,b},\qquad w_{j,b}=2^{-p_{j,b}}, \label{eq:digits}\\
  q_j&=2^{L_j},\qquad \Gamma_j=q_j^{-1}\Z/\Z .
       \notag
\end{align}
Use $q_0=1$ and $\Gamma_0=\{0\}$. All the positions are distinct, and the gap between successive positions is at least three. The grids increase and exhaust the dyadic rationals modulo one. Write $\|\alpha\|_{\T}$ for distance to zero modulo one.

For $1\le r\le h_j$ let $i_j(r)$ be the index of $s_j\restr r$. Define the center
\begin{equation}\label{eq:center}
            c_{j,b}=\sum_{r=1}^{h_j}w_{i_j(r),\,b\restr r}
                       \quad\text{in }\T.
\end{equation}
It is in $\Gamma_j$. All summands except the last belong to $\Gamma_{j-1}$. In particular, two nodes whose tree words have common prefix $s$ and whose binary labels agree through depth $|s|$ have exactly the same initial sum through that depth.

A uniform bound on all future weights, over all words and binary labels, is
\begin{equation}\label{eq:tail}
       \sum_{k>j}\sum_b w_{k,b}
                   \le 2^{-j}q_j^{-5}=:\eta_j .
\end{equation}
Indeed, all their exponents are distinct integers strictly greater than $5L_j+j$. Summing over those integers proves the bound. The exponent $5$ allows room to inspect these frequencies on time intervals of length $q_j^4$.

\begin{lemma}[Separation of signed sums]\label{lem:digits}
At a fixed node write
\[
        \beta_j(\xi)=\sum_b \xi_b c_{j,b},
        \qquad \xi_b\in\{-1,0,1\}.
\]
The $3^{b_j^*}$ sums are distinct modulo $\Gamma_{j-1}$. In particular
\[
        \operatorname{dist}(\beta_j(\xi),\Gamma_{j-1})
                         \ge q_j^{-1}\qquad(\xi\ne0).
\]
\end{lemma}
\begin{proof}
Subtract two sums. All terms from ancestors disappear modulo $\Gamma_{j-1}$. In the current block the coefficients are integers in $[-2,2]$. If a coefficient is nonzero, the first such term has absolute value at least the corresponding weight $w$. All later terms together have absolute value at most
\[
                     2w\sum_{i=1}^\infty8^{-i}=\frac{2w}7 .
\]
So the block difference is nonzero as a real number. Its absolute value is bounded by $2(8/7)$ times the first weight of the block. By \eqref{eq:digits} this is less than $1/(2q_{j-1})$. The block difference therefore cannot belong to the old grid. Distinctness follows. The lower bound is then the spacing of $\Gamma_j$, since the old grid is a subset of it.
\end{proof}

The conclusion concerns all signed sums within a single block. We will allow coincidences of label prefixes among independent infinite strings at small depths. Separation will be used after those prefixes become distinct.

\subsection{A finite trigonometric product}

Let $Q_j=q_j^4$, $M_j=q_j+Q_j$ and
\[
         I_j=\{q_j,q_j+1,\ldots,M_j-1\}.
\]
For each label $b$ at node $j$ put $\epsilon_b=(-1)^{b_{h_j}}$. Define two laws on $I_j$, with zero masses outside this interval, by
\begin{align}
  \nu_j(n)&=\frac1{Q_j}\prod_{b\in\{0,1\}^{h_j}}
           (1+\epsilon_b\cos(2\pi n c_{j,b})),\label{eq:riesz}\\
  \gamma_j(n)&=\frac1{Q_j} .\notag
\end{align}
The shift of the time interval by $q_j$ makes its lower endpoint tend to infinity. It leaves all character evaluations on the grid unchanged relative to the interval starting at zero. In particular, $\nu_j$ and $\gamma_j$ have the same prescribed range of possible times, independent of a tree bit.

\begin{lemma}\label{lem:peaks}
The function $\nu_j$ is a probability mass function. On the grid $\Gamma_j$ its transform vanishes except at the points $\beta_j(\xi)$, and there
\begin{equation}\label{eq:coeff}
     \widehat\nu_j(\beta_j(\xi))=A_j(\xi)
     :=2^{-|\supp\xi|}\prod_{b\in\supp\xi}\epsilon_b ,
     \qquad \supp\xi=\{b:\xi_b\ne0\}.
\end{equation}
For any $\alpha\in\T$ at most one point $\beta_j(\xi)$ has distance strictly less than $1/(4q_j)$ from $\alpha$. If such a point exists, then
\[
      |\widehat\nu_j(\alpha)|\le |A_j(\xi)|+2/q_j^2.
\]
If there is no such point, the bound is $2/q_j^2$. Also $\widehat\nu_j$ is $2\pi M_j$-Lipschitz in circle distance.
\end{lemma}
\begin{proof}
Every factor of \eqref{eq:riesz} is nonnegative. On expanding the product, the coefficient of $\ee(n\beta_j(\xi))$ is $A_j(\xi)$ since each nonconstant choice contributes $\epsilon_b/2$ for either sign. These frequencies are distinct by Lemma~\ref{lem:digits}. The constant coefficient is one and every nonzero grid frequency sums to zero on $I_j$, a whole number of periods. This proves normalization.

Put $K_j(t)=Q_j^{-1}\sum_{n\in I_j}\ee(nt)$. Since $A_j(\xi)=A_j(-\xi)$, the transform is
\[
             \widehat\nu_j(\alpha)
                    =\sum_{\xi} A_j(\xi)K_j(\alpha-\beta_j(\xi)).
\]
The values of $K_j$ on the grid are one at zero and zero elsewhere. This proves \eqref{eq:coeff}, including its sign for our convention of transform.

For nonzero $t$ the finite geometric sum and the inequality
$|\sin\pi t|\ge2\|t\|_\T$ give
\[
        |K_j(t)|\le
             \min\{1,(2Q_j\|t\|_\T)^{-1}\}.
\]
The sum of the absolute coefficients is
\[
     \sum_\xi |A_j(\xi)|=(1+1/2+1/2)^{b_j^*}=2^{b_j^*}\le q_j
\]
since $L_j\ge b_j^*$. At most one center of a kernel lies within $1/(4q_j)$ of the argument, by the grid spacing. The total contribution of the other terms is at most
\[
                 q_j\,\frac{2q_j}{Q_j}=2/q_j^2.
\]
Finally each function $\ee(n\alpha)$ with $n\in I_j$ is $2\pi M_j$-Lipschitz. Average that bound using the probability law.
\end{proof}

\begin{remark}
For a depth-one node there are two binary labels, with signs $+1$ and $-1$. At the two centers the transform takes values $1/2$ and $-1/2$. At their sum and difference it is $-1/4$. At every nonzero point of the preceding grid it is zero. The same four facts, with the size $2^{-k}$ for $k$ distinct labels, account for both sides of the general construction.
\end{remark}

\subsection{Choosing the law at a node}

For $T\in\Tr$ write
\begin{equation}\label{eq:lawchoice}
          \zeta_j^T=
          \begin{cases}
          \nu_j&\text{if }s_j\in T,\\
          \gamma_j&\text{if }s_j\notin T .
          \end{cases}
\end{equation}
We use $\zeta_j$ if the tree is understood. These are ideal finite laws. They will later be approximated by empirical ones. Every assertion about them so far is independent of the future choices of multiplicities and times.

For the uniform law, $\widehat\gamma_j(\alpha)\to0$ at every fixed nonzero $\alpha$ by the estimate on $K_j$. We will need cancellation at present nodes in two different senses. For a well-founded tree it is pointwise on the punctured circle. For an infinite branch it is weak after evaluation on suitable random frequencies, even though the transform remains large on them.

\section{Cancellation and branches}\label{sec:cancel}

\subsection{Nodes escaping along siblings}

The difficulty for well-founded trees is infinite branching. Though no path is infinite, the depths of the present nodes can be arbitrarily large. The next lemma separates this case from convergence to an actual branch.

\begin{lemma}\label{lem:escape}
Suppose distinct words $s_{j_m}$ have a common prefix $s$ of length $r$, have length greater than $r$, and their entries in position $r+1$ tend to infinity. Then
\[
             \widehat\nu_{j_m}(\alpha)\longrightarrow0
                    \qquad(\alpha\ne0).
\]
\end{lemma}
\begin{proof}
For a fixed $\alpha\ne0$, suppose the absolute values are bounded away from zero on a subsequence. Put $j=j_m$ on this subsequence. Lemma~\ref{lem:peaks} forces
\begin{equation}\label{eq:nearpeak}
    \|\alpha-\beta_j(\xi^{(j)})\|_\T<(4q_j)^{-1},
      \qquad |\supp\xi^{(j)}|\le k
\end{equation}
for a common integer $k$. Indeed the error $2/q_j^2$ tends to zero and the possible nearby coefficient has absolute value $2^{-|\supp\xi^{(j)}|}$.

The index $i_j(r+1)$ of the first child past $s$ tends to infinity. The tail of each center after the contribution at $s$ is bounded by the sum of weights from block $i_j(r+1)$ onwards. This tends to zero uniformly over the labels by \eqref{eq:tail}. If $r=0$, take the contribution at $s$ to be zero. All other contributions through depth $r$ belong to a single finite set of dyadic points, namely the centers at $s$.

It follows that the distance from $\alpha$ to the finite set of signed sums of at most $k$ such points tends to zero. Hence $\alpha$ itself belongs to that finite set, so $\alpha$ is dyadic. For large $j$, it belongs to $\Gamma_{j-1}\setminus\{0\}$. By Lemma~\ref{lem:digits} and \eqref{eq:coeff}, $\widehat\nu_j(\alpha)=0$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:wf}
If $T$ is well founded, then $\widehat\zeta_j^T(\alpha)\to0$ for every $\alpha\ne0$.
\end{proposition}
\begin{proof}
Failure would give infinitely many distinct present nodes with modulus bounded away from zero at a fixed nonzero argument. Begin at the root. If a child has infinitely many of these nodes among its extensions, pass to that child, keeping only these extensions. Continuing forever would give a branch in $T$. Thus at a finite prefix $s$ there remain infinitely many extensions, but each child has only finitely many of them. Discard the prefix itself if necessary. Choose a subsequence whose next entries tend to infinity. Lemma~\ref{lem:escape} contradicts the modulus bound.
\end{proof}

There is no assumption on the rate of enumeration within an infinite collection of siblings. The proof needs only that the children have distinct indices and that each ancestor precedes its descendants. This feature will also let us recover a branch from an arbitrary witness in Section~\ref{sec:recover}.

\subsection{A continuous measure for each infinite branch}

For $x\in\mathcal N$ let $i_x(r)$ denote the index of the word $x\restr r$. The successive indices increase strictly. Let $b=(b_1,b_2,\ldots)$ be independent fair bits and let $\theta$ be an independent uniform random sign. Define
\begin{equation}\label{eq:branchfreq}
        \alpha_x(b,\theta)
           =\theta\sum_{r=1}^{\infty}w_{i_x(r),b\restr r}\pmod1 .
\end{equation}
Let $\sigma_x$ denote the probability law of this random frequency. It is symmetric under sign change.

\begin{lemma}\label{lem:nonatomic}
The measure $\sigma_x$ has no atoms. The map $x\mapsto\sigma_x$ is continuous for weak convergence of probability measures on the circle.
\end{lemma}
\begin{proof}
For the positive sign the map from binary strings to frequencies is injective. At the first distinct prefix of length $r$, with $j=i_x(r)$, the two truncated sums are distinct points of $\Gamma_j$, by Lemma~\ref{lem:digits} applied to the two single labels. The subsequent tails change their difference by at most $2\eta_j<1/q_j$. The two full sums thus remain distinct. Each binary string has probability zero, so the unsigned distribution has no atoms. Its reflection and their mixture have the same property.

If two branches agree through depth $r$, use identical bits and signs for their random frequencies. The distance between these frequencies is at most $2\eta_{i_x(r)}$. This tends to zero as $r$ increases. Uniform continuity of any continuous function on $\T$ gives the claim.
\end{proof}

There are two cases for a present node and a fixed branch. At a node off the branch, the frequency has no digit in the current block. At a node on the branch, the law sees every binary label at that depth with equal probability, and this is what produces weak cancellation.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.9cm,font=\small]
\draw[ink!40,line width=.8pt] (0,0)--(10,0);
\foreach \x/\a in {1/1,3/2,5/3,7/4,9/5}{
  \draw[ink!50] (\x-0.9,-.21) rectangle (\x+.9,.21);
  \node[below,ink] at (\x,-.3) {$\a$};
}
\foreach \x in {1,5,9}{
 \fill[sea] (\x-.65,0) circle(1.8pt);
 \fill[sea] (\x+.10,0) circle(1.8pt);
 \fill[sea] (\x+.54,0) circle(1.8pt);
}
\draw[sea,thick] (1,.26) to[bend left=28] (5,.26);
\draw[sea,thick] (5,.26) to[bend left=28] (9,.26);
\node[above,sea] at (5,1.05) {Prefix blocks of a branch};
\node[below,ink] at (5,-1) {Index of the digit block};
\draw[rust,thick] (6.15,-.09)--(7.85,-.09);

\end{tikzpicture}
\caption{Schematic block indices for one branch. Each label contributes one digit in each occupied block. Block four, marked in red, is omitted. Every fixed sum of branch frequencies is then close to the preceding grid, with the quantitative bound in the proof below.}
\label{fig:grid}
\end{figure}

\subsection{Products of independent frequencies}

Let $T$ have branch $x$. In this subsection put $\sigma=\sigma_x$ and $\zeta_j=\zeta_j^T$. The following lemma is stated for all positive convolution orders. It gives control of every finite joint moment used in the Gaussian argument.

\begin{lemma}\label{lem:weak}
For each $k\ge1$ and every $F\in L^1(\sigma^{\otimes k})$ one has
\begin{equation}\label{eq:allorders}
 \int_{\T^k}F(\alpha_1,\ldots,\alpha_k)
       \widehat\zeta_j(\alpha_1+\cdots+\alpha_k)
                     \,d\sigma^{\otimes k}\ \longrightarrow\ 0.
\end{equation}
On the other hand
\begin{equation}\label{eq:norm}
       \lim_{r\to\infty}
            \int_\T |\widehat\zeta_{i_x(r)}(\alpha)|^2\,d\sigma(\alpha)
               =\frac14 .
\end{equation}
\end{lemma}
\begin{proof}
Take $k$ independent copies of \eqref{eq:branchfreq}, with bits $b^{(p)}$ and signs $\theta_p$ for $1\le p\le k$. Write $\alpha=\sum_p\alpha_p$. Conditional on the first $k-1$ frequencies, the last has no atoms. Hence $\alpha\ne0$ almost surely.

At absent nodes we use the uniform laws $\gamma_j$, which give pointwise convergence at every nonzero argument. At present nodes off the branch, every contribution to each $\alpha_p$ from earlier blocks lies on $\Gamma_{j-1}$. Block $j$ itself contributes nothing. It follows that
\[
                  \operatorname{dist}(\alpha,\Gamma_{j-1})
                          \le k\eta_j.
\]
For large $j$ this is less than $1/(4q_j)$. By Lemma~\ref{lem:digits}, the distance of $\alpha$ from every nonzero peak is then at least $3/(4q_j)$. For almost every sample, $\alpha$ is fixed and nonzero, so it is also outside the shrinking neighborhood of the zero peak eventually. The estimate in Lemma~\ref{lem:peaks} gives convergence to zero at those samples. This reasoning permits arbitrary cancellation among digits in earlier blocks. Since $|\widehat\zeta_j|\le1$, dominated convergence proves \eqref{eq:allorders} off the branch.

At a branch node $j=i_x(r)$ the $k$ independent bit strings have distinct prefixes of length $r$ for all sufficiently large $r$, almost surely. Indeed any given pair agrees forever with probability zero, and there are finitely many pairs. Truncating the frequencies at depth $r$ gives the point
\[
            \alpha^{[r]}=\sum_{p=1}^k
                   \theta_p c_{j,b^{(p)}\restr r}.
\]
When the prefixes are distinct, this is one of the peaks with support of size $k$. Its coefficient is
\begin{equation}\label{eq:rademacher}
          \widehat\nu_j(\alpha^{[r]})
                    =2^{-k}\prod_{p=1}^k(-1)^{b^{(p)}_r}.
\end{equation}
The signs $\theta_p$ choose which of the two exponential terms in a cosine is used. They have no effect on the coefficient. The error of replacing the true sum by the truncation in the transform is bounded by
\[
                  2\pi M_j k\eta_j\longrightarrow0
\]
by Lemma~\ref{lem:peaks} and \eqref{eq:tail}.

Lift $F$ to the space of signs and bits. Given $\varepsilon>0$, approximate this lift in $L^1$ within $\varepsilon$ by a function of all the signs and of the bits through a fixed finite depth. This is possible by density of finite cylinder functions. For every subsequent depth $r$ the expectation of that function times the right hand side of \eqref{eq:rademacher} is zero, since the new bits are independent and $k\ge1$. The error from the $L^1$ approximation is at most $\varepsilon$. The difference between the actual transform and the right hand side tends to zero almost surely and is bounded by two, so multiplying by the original integrable lift and applying dominated convergence is valid even on the events of prefix coincidences. This proves \eqref{eq:allorders} at the branch nodes.

For $k=1$ there are no collisions and the coefficient has absolute value $1/2$ at every depth. Taking the squared modulus and using the same tail estimate proves \eqref{eq:norm}.
\end{proof}

The coefficient in \eqref{eq:norm} is independent of the branch. In particular the same lower bound applies to every ill-founded tree, using the measure of any one of its branches. The weak cancellation and the norm bound concern different orders of quantification over the test function.

\section{A Gaussian witness with a fixed indicator}\label{sec:gaussian}

This section turns the Fourier construction into an ergodic system. We give details to address two separate points. A condition on one spectral measure must give weak convergence on the full space of observables. Also, the failure of the strong test should remain visible for bounded inputs. We will obtain a binary-valued witness with an absolute numerical gap.

\subsection{Stationary Gaussian laws}

For a symmetric probability $\sigma$ on $\T$ put
\[
                     r(m)=\int_\T\ee(m\alpha)\,d\sigma(\alpha).
\]
The function $r$ is real and even. There is a centered stationary real Gaussian process $(X_m)_{m\in\Z}$ with
\[
                   \E X_iX_j=r(i-j),\qquad \E X_0^2=1.
\]
Indeed for any finitely supported real coefficients $u_i$,
\[
   \sum_{i,j}u_i u_j r(i-j)
          =\int_\T\left|\sum_i u_i\ee(i\alpha)\right|^2\,d\sigma(\alpha)
          \ge0 .
\]
Each finite covariance matrix consequently defines a Gaussian vector by applying its positive square root to a standard real Gaussian vector. The resulting distributions are consistent, by their characteristic functions. The countable extension theorem gives a probability on $\R^\Z$ with these finite marginals. Uniqueness on cylinders shows it is shift invariant. Use the invertible shift $R$ with $R X_i=X_{i+1}$. This construction works also for singular covariance matrices.

A phase will mean a function $\exp(iY)$ where $Y$ is a finite real linear combination of the coordinates. The linear span of the phases is dense in complex $L^2$. In fact if $f\in L^2$ is orthogonal to them, the finite complex measure with density $f$ relative to the process law has zero Fourier transform on every finite coordinate marginal. Uniqueness of Fourier transforms of finite measures on Euclidean space gives zero on all cylinders. Hence the measure vanishes. This proves density.

For real linear combinations $Y,Z$ as above, and $f=\exp(iY)$, $g=\exp(iZ)$, the Gaussian characteristic function gives
\begin{align}
   \ip{R^d g}{f}
      &=\exp\left(-\tfrac12\E (R^d Z-Y)^2\right) \notag\\
      &=\E g\,\overline{\E f}\,\exp(c_d),\qquad
        c_d=\E[Y R^d Z]. \label{eq:phase}
\end{align}
The real scalar $c_d$ is a fixed finite linear combination of $r(d+m)$, with integers $m$ depending only on $Y,Z$. It is bounded independently of $d$ by $\|Y\|_2\|Z\|_2$.

\begin{lemma}\label{lem:wm}
If $\sigma$ has no atoms then $R$ is weakly mixing, in the sense that for all $f,g\in L^2$,
\[
 \frac1H\sum_{d=1}^H
       \left|\ip{R^d g}{f}-\E g\,\overline{\E f}\right|
                              \longrightarrow0.
\]
In particular $R$ is ergodic.
\end{lemma}
\begin{proof}
For fixed $m$ the average of $|r(d+m)|^2$ over $1\le d\le H$ equals
\[
 \iint \ee(m(\alpha-\beta))
      \left(\frac1H\sum_{d=1}^H\ee(d(\alpha-\beta))\right)
                             d\sigma(\alpha)d\sigma(\beta).
\]
The diagonal is null and the integrand tends to zero away from it, bounded by one. Thus this integral tends to zero. Cauchy--Schwarz gives convergence to zero for the average of the absolute value of $r(d+m)$ as well.

For phases the result follows by \eqref{eq:phase}, since $|\exp(c_d)-1|\le C|c_d|$ on the bounded range of these covariances. The conclusion is preserved under finite linear combinations by the triangle inequality. It extends by density, since changing $g$ by $g'$ costs at most $2\|g-g'\|_2\|f\|_2$ uniformly in $d$, and likewise for the other input. An invariant centered function tested against itself must then have norm zero.
\end{proof}

\subsection{Weak cancellation of the entire action}

\begin{theorem}\label{thm:gauss}
Let $T$ have an infinite branch $x$. On the Gaussian shift $R$ just constructed with $\sigma=\sigma_x$, set
\[
             B_j=\sum_d\zeta_j^T(d)R^d .
\]
Then $B_j\to P_0$ weakly on $L^2$. Along $j=i_x(r)$,
\[
             \|B_j X_0\|_2\longrightarrow\frac12 .
\]
For $A=\{X_0>0\}$ one also has
\begin{equation}\label{eq:binarygap}
       \liminf_{r\to\infty}
       \|B_{i_x(r)}\ind_A-\tfrac12\|_2\ge\frac1{2\sqrt{2\pi}} .
\end{equation}
\end{theorem}
\begin{proof}
The spectral measure is atomless by Lemma~\ref{lem:nonatomic}, so the action is weakly mixing by Lemma~\ref{lem:wm}. For phases it suffices by \eqref{eq:phase} to show
\[
               \sum_d\zeta_j^T(d)\exp(c_d)\longrightarrow1.
\]
For every $k\ge1$ the average of $c_d^k$ tends to zero. Indeed, after expanding in translates of $r$, it suffices to evaluate
\begin{align*}
   \sum_d\zeta_j^T(d)\prod_{p=1}^k r(d+m_p)
   &=\int_{\T^k}\ee\left(\sum_{p=1}^k m_p\alpha_p\right)
           \widehat\zeta_j^T\left(\sum_{p=1}^k\alpha_p\right)
                          \,d\sigma^{\otimes k}.
\end{align*}
This tends to zero by Lemma~\ref{lem:weak}. Uniform approximation of $\exp$ by its Taylor polynomials on the relevant bounded interval proves the desired limit. Contractivity of $B_j$ and density of the phases give weak convergence on the whole space.

The spectral measure of $X_0$ is exactly $\sigma$, by its covariances. The displayed norm limit follows from \eqref{eq:spectral} and \eqref{eq:norm}. To obtain \eqref{eq:binarygap}, let $Q_1$ be the orthogonal projection onto the closed complex linear span of the coordinate variables. This space is reducing for $R$, so $Q_1$ commutes with $B_j$. We claim
\[
              Q_1(\ind_A-\tfrac12)=\frac1{\sqrt{2\pi}}X_0 .
\]
For each integer $m$ the variable $X_m-r(m)X_0$ is jointly Gaussian with $X_0$ and uncorrelated with it, hence independent by factorization of the joint characteristic function. Consequently
\[
   \E[(\ind_A-\tfrac12)X_m]
       = r(m)\,\E[\ind_A X_0]
       =\frac{r(m)}{\sqrt{2\pi}},
\]
where the last equality is the integral of $t\exp(-t^2/2)/\sqrt{2\pi}$ over $t>0$. This proves the projection formula. The norm of the projected average gives the stated lower bound.
\end{proof}

There is a simpler sufficient condition for the weak part of this argument, worth recording separately. It explains why a proof using only a single covariance might miss a difficulty.

\begin{proposition}\label{prop:gausscriterion}
For any symmetric $\sigma$ and probability laws $\lambda_N$ of finite support on $\Z$, the Gaussian averages $\sum_d\lambda_N(d)R^d$ converge weakly to $P_0$ if and only if
\begin{equation}\label{eq:twocov}
        \sum_d\lambda_N(d)|r(d+m)|^2\longrightarrow0
                              \qquad\text{for every }m\in\Z.
\end{equation}
\end{proposition}
\begin{proof}
For sufficiency apply Cauchy--Schwarz to get the corresponding first absolute moments, then use the Lipschitz estimate in the proof of Lemma~\ref{lem:wm} on the fixed bounded interval of covariances in \eqref{eq:phase}. For necessity the centered variables $X_m^2-1$ are in $L^2$, and
\[
         \E[(X_{d+m}^2-1)(X_0^2-1)]=2r(d+m)^2 .
\]
To check this identity decompose $X_{d+m}=r(d+m)X_0+Z$ with $Z$ independent of $X_0$ as above. The mixed term vanishes, the $Z^2$ term cancels against centering, and $\E X_0^4=3$. Use the weak limit on these tests.
\end{proof}

Thus the order-two instance of \eqref{eq:allorders} already suffices to establish weak convergence here. The estimates off a branch will also control products of systems built from different measures. The proof ensures that the gap is not an artifact of unbounded coordinate functions.

\subsection{A binary shift version}

Take the factor generated by the events $R^{-m}A$ for $m\in\Z$. Its law on $\{0,1\}^{\Z}$ is the law of the signs $\ind_{\{X_m>0\}}$. It is weakly mixing by pullback of correlations. The origin indicator in this factor satisfies \eqref{eq:binarygap}, and weak convergence of all averages descends. When used in all slots under \eqref{eq:diag} it witnesses the same failure by Theorem~\ref{thm:laws} and its proof.

The dependence of this binary law on $x$ is continuous. For any finite set of coordinates the covariances are continuous by Lemma~\ref{lem:nonatomic}. The positive square roots of the finite covariance matrices thus converge in matrix norm. For instance one can approximate the square root function uniformly by polynomials on a compact interval containing their spectra, which are nonnegative and bounded by the common trace. Applying the matrices to the same standard Gaussian vector gives almost sure convergence of the corresponding finite vectors. No coordinate is zero with positive probability since each has variance one. Signs therefore converge almost surely at every coordinate in the chosen set, proving convergence of all cylinder probabilities.

\section{Realization below arbitrary divergent bounds}\label{sec:lists}

The finite laws have served to separate well-founded trees from trees with branches. We now turn them into ordinary sequences. It is important to retain weak convergence at every averaging length. Considering only a sequence of favorable endpoints would leave open the possibility of a different limit inside the intervening blocks.

\subsection{An averaging lemma}

We isolate the facts about block concatenation that will also be used for increasing pairs. Consider a sequence $(y_n)$ of vectors bounded in norm by $C$. Let
\[
             S_0<S_1<S_2<\cdots
\]
be positive integers. Call the indices from $S_{j-1}+1$ through $S_j$ stage $j$. Partition each stage into finitely many nonempty successive intervals, called cycles. Write $\overline y_{I}$ for the average over a cycle $I$, $L(I)$ for its length and $m(I)$ for the number of indices before it. Suppose
\begin{align}
   &S_{j-1}/S_j\longrightarrow0,\qquad
      \max_{I\text{ in stage }j}\frac{L(I)}{m(I)}\longrightarrow0,
                      \label{eq:cyclelimits}\\
   &\max_{I\text{ in stage }j}\|\overline y_I-y_j^*\|
               \longrightarrow0                                      \label{eq:cycletarget}
\end{align}
for some bounded vectors $y_j^*$.

\begin{lemma}\label{lem:cycles}
Under \eqref{eq:cyclelimits}--\eqref{eq:cycletarget},
\[
       \left\|\frac1{S_j}\sum_{n=1}^{S_j}y_n-y_j^*\right\|
                   \longrightarrow0 .
\]
If $y_j^*\to y$, then $N^{-1}\sum_{n\le N} y_n\to y$ over all integers $N$. Conversely, convergence of the initial-segment averages to $y$ implies $y_j^*\to y$.
\end{lemma}
\begin{proof}
At $S_j$ the preceding stages, including the initial segment, weigh $S_{j-1}/S_j$. The remaining average is a convex combination of completed cycles in the stage. The error relative to $y_j^*$ is bounded by
\[
   (C+\sup_i\|y_i^*\|)\,\frac{S_{j-1}}{S_j}
        +\max_{I\text{ in stage }j}\|\overline y_I-y_j^*\|.
\]
This tends to zero and also proves the converse. For an intermediate time $N$ in cycle $I$ of stage $j$, the weight of an incomplete final cycle is at most $L(I)/m(I)$. The rest is a convex combination of the preceding stage endpoint average and completed cycles from stage $j$. Both contributions converge to $y$ under the stated assumption, uniformly over choices of the intermediate time.
\end{proof}

We apply this lemma to scalars, to vectors of $L^2$, and to signed mass functions in $\ell^1$. In the weak convergence assertion the scalar version is used separately for each fixed pair of tests. There is no uniformity over the Hilbert space unit ball in that assertion.

\subsection{A criterion for realizing a tree}

For a given $T\in\Tr$ suppose a tuple $a$ satisfies \eqref{eq:diag}. For each $N$ denote the empirical law of $d=a_2-a_1$ by $\lambda_N$. Suppose further that there are stages and cycles as in \eqref{eq:cyclelimits} with
\begin{equation}\label{eq:realize}
 \max_{I\text{ in stage }j}
      \left\|\frac1{L(I)}\sum_{n\in I}\delta_{d(n)}
                                   -\zeta_j^T\right\|_1\longrightarrow0.
\end{equation}
Then Lemma~\ref{lem:cycles} with values in $\ell^1$ gives
\begin{equation}\label{eq:endpoint}
                         \|\lambda_{S_j}-\zeta_j^T\|_1\to0 .
\end{equation}

\begin{proposition}\label{prop:realize}
Under these hypotheses,
\[
   T\in\WF\quad\Longleftrightarrow\quad d\in\cH
          \quad\Longleftrightarrow\quad d\in\cW
          \quad\Longleftrightarrow\quad a\in\cE_\ell .
\]
For a well-founded tree, $J,P,D$ hold on every system of ergodic slots. For every branch of an ill-founded tree, the associated Gaussian system in all slots has $J,P,\dw$ and fails $D$, with the lower bound in \eqref{eq:binarygap} along the endpoints corresponding to the branch.
\end{proposition}
\begin{proof}
For a well-founded tree use Proposition~\ref{prop:wf} and Lemma~\ref{lem:cycles} with the scalar sequence $\ee(d(n)\alpha)$ for each fixed $\alpha\ne0$. Its cycle average differs from $\widehat\zeta_j^T(\alpha)$ by at most the discrepancy in \eqref{eq:realize}. We obtain $d\in\cH$. Corollary~\ref{cor:global} and $\cH\subseteq\cW$ give all the stated conclusions.

Conversely let $x$ be a branch and $R$ its shift from Theorem~\ref{thm:gauss}. For any $f,g\in L^2$, take the averages of the scalar sequence $\ip{R^{d(n)}f}{g}$. The discrepancy in \eqref{eq:realize} costs at most its product with $\|f\|_2\|g\|_2$. The weak convergence in that theorem and Lemma~\ref{lem:cycles} give
\[
                    M_N(R,d)\longrightarrow P_0\quad\text{weakly}.
\]
For the centered indicator in \eqref{eq:binarygap}, \eqref{eq:endpoint} transfers the norm lower bound to the designated endpoints by the triangle inequality and unitarity. Thus $d\notin\cW$, and hence $d\notin\cH$. Taking all slots equal to $R$, the implication from weak convergence to $J$ and $P$ in the proof of Theorem~\ref{thm:laws} applies. The first two slots fail the strong difference test. This proves $a\notin\cE_\ell$.
\end{proof}

\subsection{Repetitions and slow envelopes}

Fix $g\colon\N\to\N$ tending to infinity. For each $j$ the following ideal law $\omega_j^T$ on rows has just two possible values according to the membership bit of $s_j$. Choose $u$ uniformly on $\{j+1,\ldots,2j\}$ and an independent integer $d$ of law $\zeta_j^T$. Form the first two coordinates $(u,u+d)$. Fill the remaining coordinates independently and uniformly on $\{j+1,\ldots,2j\}$, independently of $u,d$.

The pushforward under the difference map is $\zeta_j^T$. Each coordinate belongs to $[j+1,2j+M_j]$. Translation by $e_1+e_2$ is realized by increasing $u$ by one, leaving $d$ unchanged. Translation by $e_i$, $i\ge3$, increases just the indicated independent coordinate. Thus for every required direction $v$,
\[
               \|\tau_v\omega_j^T-\omega_j^T\|_1\le 2/j .
\]
Each law is supported on at most $j^{\ell-1} Q_j$ points. Choose a positive integer $P_j$ at least $2j^\ell Q_j$, independently of the bit. Round all masses down to multiples of $1/P_j$ and assign the missing mass to one point of the support. The error in $\ell^1$ is at most $1/j$. Realize the rounded law as the empirical distribution of one list of length $P_j$, in a fixed order. The two possible lists can be prepared before reading the tree. Pushforward decreases the $\ell^1$ discrepancy and the translation discrepancy is now at most $4/j$.

Choose $R_j$ so that $g(n)\ge 2j+M_j$ whenever $n\ge R_j$. Start with $S_0$ copies of the all-one row, where $S_0\ge\max(R_1,P_1)$. At stage $j$, repeat the selected list a positive whole number of times, enough that the new endpoint satisfies
\begin{equation}\label{eq:listlength}
       S_j\ge(j+1)\max\{S_{j-1},P_{j+1}\},
                  \qquad S_j\ge R_{j+1}.
\end{equation}
These choices can be made independent of every tree bit. The rows in the initial segment satisfy the size restriction because $g$ is positive. All later rows satisfy it by the choice of $R_j$, and every coordinate tends to infinity with the stage.

Use each whole list as a cycle. Then \eqref{eq:cyclelimits} holds because $P_j/S_{j-1}\le1/j$, and \eqref{eq:realize} holds by construction. To verify \eqref{eq:diag} for actual prefixes, apply Lemma~\ref{lem:cycles} to
\[
                y_n=\delta_{a(n)+v}-\delta_{a(n)}
\]
in $\ell^1(\Z^\ell)$ with $y_j^*=0$. The vector norm is at most two, and the complete cycle average has norm at most $4/j$. This proves the required convergence at every integer.

For fixed $g$, this defines a continuous map from $\Tr$ to $\mathscr S_\ell$. In fact each row after the initial segment depends on a single bit at a predetermined node. Proposition~\ref{prop:realize} gives the desired reduction. The restrictions on the coordinates and divergence are Borel, since each involves countable operations on individual rows. This proves the lower bound in Theorem~\ref{thm:class}, completing that theorem. Composing the map with $a\mapsto a_2-a_1$ gives the lower bound in Theorem~\ref{thm:diagonal}, since the differences are nonnegative and tend to infinity. The upper bound is Proposition~\ref{prop:wupper}.

\begin{corollary}\label{cor:hartman}
The class $\cH$ of sequences with cancellation of all nontrivial characters is complete coanalytic, even for nonnegative divergent sequences below any given divergent positive integer bound.
\end{corollary}
\begin{proof}
The same difference map has values at most $g(n)$, including the finite prefix. Use Proposition~\ref{prop:realize} and the upper bound in Proposition~\ref{prop:wupper}.
\end{proof}

\subsection{Compact families and the two implications}

The compact image of $\Tr$ in the construction above consists entirely of tuples satisfying \eqref{eq:diag}. Consequently $P$ and $D$ together imply $J$ everywhere on this compact family. All the complexity there arises from the opposite implication. In particular the universal assertion
\[
      \text{on every system, }J\Longrightarrow D
\]
is itself complete coanalytic for $\ell\ge2$, as is the universal assertion that $J$ implies $P$ and $D$ together. For the upper bound repeat Proposition~\ref{prop:symbolic} with only the indicated implication. For hardness the same reduction works by Proposition~\ref{prop:realize}.

The ranks of the well-founded test trees on this compact image are unbounded among the countable ordinals. Otherwise Proposition~\ref{prop:bounded} would make the successful part Borel relative to the compact image, giving a Borel preimage $\WF$. This also shows why restricting the input range at each integer, even by a very small divergent bound, gives no uniform bound on the ranks.

\section{Long constant intervals and the logarithmic scale}\label{sec:plateau}

We turn to strictly increasing integer sequences. A plateau in the difference can dominate a positive fraction of an initial segment even if its fraction among all intervals is small. This property rules out strong convergence for every nontrivial action. The weak test then has a simple interpretation.

\subsection{The cost of moving away from the diagonal}

For $a\in\cC_h$ write
\[
      a_i(n)=n+b_i(n),\qquad i=1,2.
\]
Then both $b_i$ are nonnegative nondecreasing integers, bounded by $h(n)$. Conversely these conditions suffice for the pair to belong to $\cC_h$. Requiring increments $1$ or $2$ for the original sequences means the increments of the offsets $b_i$ are $0$ or $1$.

Put $d(n)=b_2(n)-b_1(n)$. Define the total variation of the first $N$ entries by
\[
    V_N(d)=|d(1)|+\sum_{n=1}^{N-1}|d(n+1)-d(n)|.
\]
For the pair just described,
\begin{equation}\label{eq:budget}
                V_N(d)\le b_1(N)+b_2(N)\le2h(N).
\end{equation}
Indeed $|b_2(1)-b_1(1)|\le b_1(1)+b_2(1)$, and the increments are bounded in absolute difference by their sum. There is also a converse up to the factor two. Put $d(0)=0$, $\Delta d(n)=d(n)-d(n-1)$, and let
\begin{equation}\label{eq:split}
 b_2(N)=\sum_{n=1}^N (\Delta d(n))_+,
 \qquad
 b_1(N)=\sum_{n=1}^N (-\Delta d(n))_+ .
\end{equation}
Here $x_+=\max(x,0)$. Then $b_2-b_1=d$ and $b_1+b_2=V_N(d)$ at time $N$. In particular $V_N(d)\le h(N)$ suffices for a realization in the window. If $|\Delta d(n)|\le1$ at each step, the increment restriction is automatic.

\begin{lemma}\label{lem:windowdiag}
All pairs in $\cC_h$ satisfy \eqref{eq:diag}. Consequently $a\in\cE_2$ if and only if $d\in\cW$.
\end{lemma}
\begin{proof}
The equality $a(n)+(1,1)=a(n+1)$ holds except when some offset increases. Among $n<N$ there are at most $b_1(N)+b_2(N)$ exceptions since offsets are integer and nondecreasing. After canceling matching terms in the empirical measures we get
\[
          \|\tau_{(1,1)}\mu_N-\mu_N\|_1
                  \le\frac{2+4h(N)}{N}\longrightarrow0 .
\]
Apply Theorem~\ref{thm:diagonal}.
\end{proof}

\subsection{A plateau criterion on a single sequence}

Say $d$ has long constant intervals if there exist integers $0\le p_j<q'_j$, with $q'_j\to\infty$, such that $d$ is constant on $(p_j,q'_j]\cap\Z$ and
\begin{equation}\label{eq:long}
                    q'_j-p_j\ge c q'_j
\end{equation}
for some $c>0$ independent of $j$. The value on the interval may depend on $j$.

\begin{lemma}\label{lem:nostrong}
If $d$ has long constant intervals, the strong limit $M_N(R,d)\to P_0$ is impossible on any nontrivial probability space with an invertible probability preserving $R$.
\end{lemma}
\begin{proof}
Choose a nonzero centered $f\in L^2$, and set $F_N=\sum_{n\le N}R^{d(n)}f$, $F_0=0$. Strong convergence would give $\|F_N\|_2=o(N)$. Hence
\[
                  \|F_{q'_j}-F_{p_j}\|_2=o(q'_j).
\]
This is valid even if $p_j$ stays bounded on a subsequence, since $\max_{0\le p\le q}\|F_p\|_2=o(q)$. If $k_j$ denotes the common exponent on the interval, the difference is $(q'_j-p_j)R^{k_j}f$ and has norm at least $c q'_j\|f\|_2$, a contradiction.
\end{proof}

We next examine the weak test. If a probability preserving transformation on a standard probability space is ergodic and has an atom of positive mass, it is a finite cyclic system modulo null sets. Indeed the images of the atom have equal masses and are either identical or disjoint modulo null sets, so there are finitely many. Their union is invariant and has full measure. This case gives no distinction between weak and strong convergence on the finite-dimensional $L^2$.

\begin{lemma}\label{lem:atomless}
Suppose $M_N(R,d)\to P_0$ weakly on an atomless probability space. Then $d$ escapes finite sets in density. Conversely, escape in density gives this weak convergence for every strongly mixing invertible transformation.
\end{lemma}
\begin{proof}
If escape fails, some individual integer $k$ has empirical mass at least $\delta>0$ for infinitely many $N$. This follows by selecting a single value in a fixed finite set along a subsequence. Choose a measurable set $A$ with $0<\rho(A)<\delta$. Such sets exist by repeatedly splitting a positive-measure set into two positive parts and retaining the smaller one. Positivity gives along those $N$
\[
        \ip{M_N(R,d)\ind_A}{R^k\ind_A}
                    \ge\delta\,\rho(A)>\rho(A)^2 .
\]
The strict gap contradicts the proposed weak limit.

For the converse, in a strongly mixing invertible system the correlation $\ip{R^k f}{g}$ tends to $\int f\,d\rho\,\overline{\int g\,d\rho}$ as $|k|\to\infty$. The negative direction follows by taking adjoints. Given a tolerance, use the mixing bound outside a fixed finite set and boundedness of the correlations on that set. Its empirical mass tends to zero by escape.
\end{proof}

\begin{proposition}\label{prop:plateaus}
If $d$ has long constant intervals, then $d\in\cW$ exactly when $d$ fails to escape finite sets in density.
\end{proposition}
\begin{proof}
When escape fails, no atomless ergodic system can satisfy the weak premise by Lemma~\ref{lem:atomless}. In the remaining ergodic systems the weak premise implies strong convergence by finite dimensionality. This proves $d\in\cW$.

When escape holds, take the two-sided shift on independent fair bits. It is strongly mixing, since cylinder events become independent under all sufficiently large shifts in either direction, and their indicators span a dense subspace in $L^2$. It thus satisfies the weak test and fails the strong one by Lemma~\ref{lem:nostrong}. This proves $d\notin\cW$.
\end{proof}

The proof gives a single fixed witness for all the negative cases in this proposition. Theorem~\ref{thm:cardinal} shows how drastically this can change when long intervals are no longer forced.

\subsection{Counting changes on geometric intervals}

Write $C_N(d)=\#\{n<N:d(n+1)\ne d(n)\}$. We have $C_N(d)\le V_N(d)$, using integrality. The following lemma needs only the number of changes.

\begin{lemma}\label{lem:log}
If $C_N(d)\le A\log N$ for infinitely many $N\ge2$ and a finite $A$, then $d$ has long constant intervals.
\end{lemma}
\begin{proof}
Consider the intervals $(2^m,2^{m+1}]$ for $m\ge0$. For each of the specified $N$, let $L=\lfloor\log_2 N\rfloor$. The intervals with $\lfloor L/2\rfloor\le m<L$ are disjoint and have right endpoints at most $N$. The sum of the numbers of changes internal to them is at most
\[
                 C_N(d)\le A(L+1)\log 2.
\]
One of these at least $L/2$ intervals therefore has at most $B=\lceil4A\log 2\rceil$ internal changes. It splits into at most $B+1$ constant intervals. One has length at least $2^m/(B+1)$, at least $1/(2B+2)$ times its own right endpoint. The indices $m$ so obtained tend to infinity along the given scales. This proves \eqref{eq:long}.
\end{proof}

Suppose $\liminf h(n)/\log n<\infty$. By \eqref{eq:budget} and Lemma~\ref{lem:log}, every difference from $\cC_h$ has long constant intervals. Lemma~\ref{lem:windowdiag} and Proposition~\ref{prop:plateaus} now prove the density criterion in part~2 of Theorem~\ref{thm:window}. If $h$ does not tend to infinity, there are infinitely many indices where it is bounded by one fixed integer. Each nondecreasing offset is then bounded everywhere and eventually constant. A bounded difference belongs to $\cW$, proving part~1.

\begin{example}\label{ex:log}
For $a_1(n)=n$ and $a_2(n)=n+\lfloor\log_2 n\rfloor$, escape is immediate and the plateaux are the dyadic intervals up to a change of endpoints. The negative case of Proposition~\ref{prop:plateaus} gives a Bernoulli witness. More generally a nondecreasing unbounded integer offset $d(n)=o(n)$ with $\liminf d(n)/\log n<\infty$ gives the same conclusion for $(n,n+d(n))$. This includes $d(n)=\lfloor\log\log(n+3)\rfloor$. Here the offset can spend nearly all the time in some initial segments at one single value.
\end{example}

\section{Exact complexity in the slower windows}\label{sec:borel}

In part~2 of Theorem~\ref{thm:window}, write out failure of escape using only inequalities on finite segments. The condition is
\begin{equation}\label{eq:sigma}
 \exists b\in\N_0\quad \exists m\in\N\quad
 \forall L\in\N\quad\exists N\ge L:
       \quad m\,\#\{n\le N:|d(n)|\le b\}\ge N .
\end{equation}
For fixed $b,m,L$ the union over $N$ is open, since each inequality depends on finitely many coordinates. This proves the $\bs$ upper bound relative to $\cC_h$. We give the converse reduction, including the Borel completeness argument, since $h$ here can increase arbitrarily slowly.

\subsection{A universal test at the third additive level}

For a binary array $z\in\{0,1\}^{\N\times\N}$ let
\[
         \mathscr I=\{z:\exists i\text{ with }z(i,t)=1
                                       \text{ for infinitely many }t\}.
\]
This is $\bs$ by the same quantifier form as \eqref{eq:sigma}.

\begin{lemma}\label{lem:sigma}
Every $\bs$ subset of a zero-dimensional Polish space is a continuous preimage of $\mathscr I$.
\end{lemma}
\begin{proof}
Write the subset of $Y$ as $\bigcup_i\bigcap_k U_{ik}$ with $U_{ik}$ open. Since $Y$ has a countable clopen base, for each $i,k$ there is an increasing sequence of clopen sets $U_{ik,t}$ with union $U_{ik}$. For $t\ge1$ define
\[
     m_i(y,t)=\max\{m\in\{0,\ldots,t\}:y\in U_{ik,t}
                                           \text{ for all }1\le k\le m\}
\]
and put $m_i(y,0)=0$. For fixed $i,t$ it is locally constant in $y$ by finite clopen tests. For fixed $i,y$ it is nondecreasing in $t$ and is unbounded exactly when $y\in\bigcap_k U_{ik}$. Set $z(i,t)=1$ precisely when $m_i(y,t)>m_i(y,t-1)$. This continuous array map gives the claimed reduction.
\end{proof}

\subsection{Realizing array rows by long plateaux}

Assume $h(n)\to\infty$. In this construction no other rate condition on $h$ is needed. To an array $z$ associate integer targets
\[
       k_t=\min\bigl(\{i\le t:z(i,t)=1\}\cup\{t\}\bigr),
            \qquad k_0=0.
\]
If some row $i$ is one infinitely often then $k_t\le i$ infinitely often. If every row has only finitely many ones, then for every fixed $b$ all the rows through $b$ eventually vanish, giving $k_t\to\infty$.

Choose integers $S_0<S_1<\cdots$, independently of the array, with
\begin{align}
 h(n)&\ge t(t+1)/2 &&(n>S_{t-1}), \label{eq:slowbudget}\\
 S_t&\ge (t+1)(S_{t-1}+t) &&(t\ge1). \label{eq:slowtime}
\end{align}
Start $S_0$ sufficiently large for \eqref{eq:slowbudget} at $t=1$. At each step impose \eqref{eq:slowtime} and the next tail bound, possible by divergence of $h$.

Set $d(n)=0$ through time $S_0$. In stage $t$ move from $k_{t-1}$ to $k_t$ by unit steps, using exactly $|k_t-k_{t-1}|$ entries, and hold there for the rest of the stage. The variation added is at most $t$. Hence $V_n(d)\le t(t+1)/2$ during the stage. By \eqref{eq:slowbudget} and \eqref{eq:split} we obtain a pair in $\cC_h$ with increments restricted to $\{1,2\}$. Its dependence on the array is continuous since each initial segment uses finitely many targets.

The terminal constant interval of stage $t$ has length at least $S_t-(S_{t-1}+t)$, which is at least $t S_t/(t+1)$. These are long constant intervals. If $z\in\mathscr I$, the difference fails escape because at infinitely many of the endpoints almost all entries are bounded by one fixed row index. If $z\notin\mathscr I$, the difference tends to infinity, including on the transitions, which stay between consecutive targets. Lemma~\ref{lem:windowdiag} and Proposition~\ref{prop:plateaus} give
\[
                  z\in\mathscr I
                     \quad\Longleftrightarrow\quad a(z)\in\cE_2 .
\]
Together with Lemma~\ref{lem:sigma} and \eqref{eq:sigma} this proves the completeness assertion of part~2 of Theorem~\ref{thm:window}.

The construction uses both directions of motion in the difference. Although each sampled time is increasing, a unit increase in the first offset decreases the difference. It is this freedom that lets the difference return to small values at arbitrarily late stages while the two times continue to increase.

\section{Increasing pairs above the threshold}\label{sec:cycles}

Suppose now that $h(n)=o(n)$ and $h(n)/\log n\to\infty$. The task is to realize the ideal difference laws \eqref{eq:lawchoice} inside a variation budget. A long cycle allows accurate sampling with little cost in variation. A short cycle keeps intermediate prefixes close to the required averages. The superlogarithmic assumption allows both properties simultaneously, including when $h(n)/\log n$ grows very slowly.

\subsection{Choice of times}

Recall $I_j=[q_j,M_j-1]\cap\Z$ and $M_j=q_j+Q_j$. In this section $M_j$ without arguments is the upper bound on the difference at stage $j$. All timing decisions below are independent of $T$.

For every $j$ choose $U_j$ so large that
\begin{equation}\label{eq:fastbudget}
 U_j\ge 32j^2 M_j,\qquad
 h(n)\ge 20jM_j\log(n+1)\qquad(n\ge U_j).
\end{equation}
Choose $S_0\ge U_1$ and set $d(n)=0$ through this initial segment. At stage $j$ start with $N=S_{j-1}\ge U_j$. A cycle beginning after $N$ has length
\begin{equation}\label{eq:length}
                        L=\lfloor N/j\rfloor .
\end{equation}
Replace $N$ by $N+L$ and repeat this rule until the first completed cycle for which
\begin{equation}\label{eq:endfast}
              N\ge\max\{(j+1)S_{j-1},U_{j+1}\}.
\end{equation}
Set $S_j=N$ there. There is such a cycle since for $N\ge U_j$,
\[
                    \frac{N}{2j}\le L\le\frac Nj .
\]
The new endpoint is at least $1+1/(2j)$ times the previous one. The number of cycles in a stage can be very large, but is finite. Equations \eqref{eq:length} and \eqref{eq:endfast} give \eqref{eq:cyclelimits}.

\subsection{A cycle traversing an interval}

At the beginning of stage $j\ge2$ the preceding value of $d$ will be $q_{j-1}$. At the beginning of later cycles of the same stage it will be $q_j$. For the very first cycle it is zero. Write $b$ for this starting value. In all cases $0\le b\le q_j$.

In a cycle make the following excursion. First rise by unit steps to $q_j$. Then visit $q_j,q_j+1,\ldots,M_j-1$ in order. Descend by unit steps to $q_j$ and end there. At any visited value, one may wait before taking the next step. Counting only the steps that change the value, the required number of entries is
\begin{equation}\label{eq:ramp}
          W=(q_j-b)+2(Q_j-1)\le3M_j .
\end{equation}
When $b=q_j$, waiting at $q_j$ before beginning the ascent is allowed. There is no need to spend an entry at the starting point unless it is included among the waiting times.

Let $D=L-W>0$, using \eqref{eq:fastbudget} and \eqref{eq:length}. Approximate the law $\zeta_j^T$ by multiplicities of total size $D$ on $I_j$. Round each $D\zeta_j^T(k)$ down to an integer and give the shortfall to $q_j$. Insert the corresponding multiplicities as waiting times on the ascending visit to each value of $I_j$, including the top before descending. The extra steps in \eqref{eq:ramp} are counted separately. The total length is exactly $L$ and the last value is $q_j$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.68cm,y=.68cm,font=\small]
 \draw[ink!35] (0,0) -- (14,0);
 \draw[ink!35,dashed] (0,1) -- (14,1);
 \draw[ink!35,dashed] (0,5) -- (14,5);
 \node[left] at (0,0) {$b$};
 \node[left] at (0,1) {$q_j$};
 \node[left] at (0,5) {$M_j-1$};
 \draw[rust,line width=1pt] (0,0)--(1,1) (3,1)--(4,2)
              (5,2)--(7,4) (9,4)--(10,5) (11,5)--(15,1);
 \draw[sea,line width=2.2pt] (1,1)--(3,1) (4,2)--(5,2)
               (7,4)--(9,4) (10,5)--(11,5);
 \draw[ink,->] (0,-.48)--(15,-.48) node[below left]{time};
 \node[sea,fill=white,inner sep=2pt] at (4.75,5.05) {waiting};
 \draw[sea,->] (5.6,4.8)--(7.6,4.1);
 \node[rust,fill=white,inner sep=2pt] at (12.8,5.05) {return};
\end{tikzpicture}
\caption{One cycle of the difference, with an illustrative small range. The horizontal portions encode the prescribed masses. The cost in variation depends only on the transitions.}
\label{fig:cycle}
\end{figure}

If $\lambda_I$ is the empirical difference law of this cycle, the normalized waiting times alone have $\ell^1$ error at most $2Q_j/D$. The transition entries, with arbitrary law, weigh only $W/L$. Therefore
\begin{equation}\label{eq:costcycle}
  \|\lambda_I-\zeta_j^T\|_1
       \le\frac{2Q_j}{L}+\frac{2W}{L}
       \le\frac{8M_j}{L}\le\frac1{2j}.
\end{equation}
The last inequality uses $L\ge N/(2j)$ and $N\ge32j^2 M_j$. This proves \eqref{eq:realize}. Also $d(n)\to\infty$, since all entries during stage $j\ge2$ are at least $q_{j-1}$. Its increments have absolute value at most one throughout the entire sequence, including the joins between cycles.

\subsection{Paying for every cycle}

It remains to prove a bound on cumulative variation. In particular, a bound at the stage endpoints alone would not be enough for nonmonotone $h$.

\begin{lemma}\label{lem:variation}
At every time $n$ in stage $j$,
\[
                  V_n(d)\le 3M_j(1+4j\log n).
\]
\end{lemma}
\begin{proof}
For any completed cycle of stage $i\le j$, including those of all previous stages, the ratio of its new endpoint to the preceding endpoint is at least $1+1/(2i)\ge1+1/(2j)$. The logarithm of this ratio is at least $1/(4j)$, since $\log(1+x)\ge x/2$ for $0\le x\le1$. The product of the ratios for all cycles completed by time $n$ is at most $n/S_0\le n$. Their number is thus bounded by $4j\log n$. At most one additional cycle is in progress.

Every one of these cycles costs at most $3M_i\le3M_j$ in variation, counting the transition from its predecessor as part of the cycle. The initial segment costs zero. Summation proves the bound.
\end{proof}

For $n\ge U_j$, this bound is at most $20j M_j\log(n+1)$, hence at most $h(n)$ by \eqref{eq:fastbudget}. The split in \eqref{eq:split} supplies a pair $a$ in the required window with increments $1$ or $2$ and difference $d$. It satisfies \eqref{eq:diag} by Lemma~\ref{lem:windowdiag}.

The entire mapping from trees to pairs is continuous. Each cycle reads the prescribed membership bit to choose its waiting times. All cycle lengths are fixed in advance. The split uses only earlier differences, so specifying finitely many bits determines every requested finite prefix. The image is compact. Applying Proposition~\ref{prop:realize} and the coanalytic upper bound proves part~3 of Theorem~\ref{thm:window}. This completes the trichotomy.

\subsection{Consequences for variation and for individual growth}

The preceding construction can be stated without any reference to joint ergodicity. Put
\[
       \cV_h=\{d\in\Z^\N: V_N(d)\le h(N)
                                      \text{ for every }N\}.
\]
This space is compact, since the constraints are closed and $|d(n)|\le h(n)$ at each coordinate. The argument also gives exact complexity for this direct space of single exponents.

\begin{corollary}\label{cor:variation}
For any $h\colon\N\to\N_0$, the set $\cV_h\cap\cW$ satisfies the same three conclusions as in Theorem~\ref{thm:window}, with $d$ in place of $a_2-a_1$. No sublinear bound on $h$ is needed. All three assertions persist if $d$ is required to be nonnegative and $|\Delta d(n)|\le1$.
\end{corollary}
\begin{proof}
If $h$ is bounded along a subsequence, monotonicity of $V_N$ forces bounded total variation, hence eventual constancy. For the intermediate case use Lemma~\ref{lem:log} and Proposition~\ref{prop:plateaus} directly, then the array construction in Section~\ref{sec:borel}. That construction provides nonnegative $d$ with $|\Delta d(n)|\le1$ and the required total variation bound.

For the last case, replacing $h(n)$ by $\min\{h(n),\lfloor\sqrt n\rfloor\}$ preserves superlogarithmic growth. The fast construction then gives a reduction from $\WF$ already inside the restricted class. The upper bound follows from Proposition~\ref{prop:wupper}.
\end{proof}

\begin{corollary}\label{cor:globalwindow}
If $\liminf h(n)/\log n<\infty$, no sequence in $\cV_h$ has cancellation \eqref{eq:character}. If $h(n)/\log n\to\infty$, the class $\cV_h\cap\cH$ is complete coanalytic, even with the increment and sign restrictions in Corollary~\ref{cor:variation}.
\end{corollary}
\begin{proof}
In the first case use the long intervals from Lemma~\ref{lem:log}. Strong convergence on the nontrivial two-point cyclic system would follow from character cancellation at $1/2$, contrary to Lemma~\ref{lem:nostrong}. In the second case Proposition~\ref{prop:realize} gives the same reduction for $\cH$ as for $\cW$.
\end{proof}

In particular the obstruction at logarithmic cost already appears in the parity character. The construction above that cost simultaneously cancels every nonzero frequency in the well-founded case.

For pairs one can ask instead whether $J$ itself holds on all individually ergodic systems in the window. The same dichotomy as in Corollary~\ref{cor:globalwindow} follows in the sublinear windows, with $a$ in $\cC_h$ and the global joint assertion in place of $\cH$. Indeed use Corollary~\ref{cor:global}, the estimate $V_N(d)\le2h(N)$ and the fast realization. On the slow side there are still many pairs for which \eqref{eq:class} holds. The global assertion separates them from the tuples that pass the tests by actual convergence on every ergodic choice of slots.

\begin{example}
Set $h(n)=\lfloor\sqrt n\rfloor$. Both members of each pair in the resulting compact family have range of natural density one. In fact $a_i(n)/n\to1$ and strict increase imply this by inversion of the counting function. Both have only a zero-density set of indices at which the increment is two, since there are at most $h(N)$ such increments up to $N$. Despite these two restrictions, the successful pairs in this family have unbounded test-tree rank. A bound would contradict Lemma~\ref{lem:wf} exactly as in Section~\ref{sec:lists}.
\end{example}

\section{Which trees can one system detect?}\label{sec:witnesses}

We now give a more precise form of the cardinality result. Fix either realization of trees, from Section~\ref{sec:lists} or Section~\ref{sec:cycles}, and denote the resulting tuple by $a(T)$. A fixed standard system \emph{detects} $T$ if $J$ and the conjunction of $P,D$ differ on this system for $a(T)$. For a tree $T$ write
\[
             [T]=\{x\in\mathcal N:x\restr r\in T
                                       \text{ for all }r\}.
\]
For each $x$ let $T_x$ be the tree consisting of just the prefixes of $x$, including the root.

\begin{theorem}[Detection by one system]\label{thm:detection}
For each fixed standard system there are disjoint countable sets $F,G\subseteq\mathcal N$ such that its detected trees are exactly
\begin{equation}\label{eq:hits}
           \{T:[T]\cap F\ne\varnothing,\ [T]\cap G=\varnothing\}.
\end{equation}
Conversely, every choice of disjoint countable $F,G$ gives the detected trees of some standard system. One can use the same transformation in every slot. If $G$ is empty this transformation can be taken weakly mixing.
\end{theorem}

The second countable set in \eqref{eq:hits} is necessary in general. Adding a new branch can destroy weak convergence, causing both sides of the equivalence to fail on a previously detecting system. We first prove a localization property for the Fourier estimates that treats arbitrary finite measures.

\subsection{Localization to one branch}

Let $H_x$ be the subgroup of $\T$ generated by the unsigned points $\alpha_x(b,+1)$ for all infinite binary $b$. Each $H_x$ is Borel. In fact the unsigned map is continuous for fixed $x$ by \eqref{eq:tail}, so its image is compact. Each $H_x$ is a countable union of compact sets of signed sums of bounded length, allowing repetitions.

\begin{lemma}\label{lem:offgeneral}
Suppose $\alpha\ne0$ is a finite signed sum of frequencies from branches $x_1,\ldots,x_k$, with repetitions allowed. As $j$ tends to infinity through nodes which are prefixes of none of these branches,
\[
                         \widehat\nu_j(\alpha)\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Every contributing frequency has a digit only on its own branch. At the indicated indices the truncated part before block $j$ lies on $\Gamma_{j-1}$ and the remainder has size at most $\eta_j$. The sum lies within $k\eta_j$ of that same grid. Thus for large $j$ it misses all neighborhoods of nonzero peaks in Lemma~\ref{lem:peaks} by Lemma~\ref{lem:digits}. It also misses the neighborhood of zero eventually since $\alpha\ne0$. Apply the bound $2/q_j^2$.
\end{proof}

\begin{lemma}\label{lem:prefixlimit}
Suppose $j_m\to\infty$ and the words $s_{j_m}$ tend in prefixes to $x\in\mathcal N$. This means that for each $r$, all sufficiently late words extend $x\restr r$. If
\[
            \limsup_m |\widehat\nu_{j_m}(\alpha)|>0 ,
\]
then $\alpha\in H_x$. If $\alpha\ne0$ and none of the words is itself a prefix of $x$, the limsup is zero.
\end{lemma}
\begin{proof}
Pass to a subsequence satisfying \eqref{eq:nearpeak}, with a fixed number of summands and a fixed sign for each one. If there are no summands, $\alpha=0\in H_x$. Otherwise extend the chosen binary labels to infinite strings, say by appending zeros. Pass to a further subsequence along which these finitely many strings each converge in the product topology.

For fixed $r$, the first $r$ digits of every center then agree eventually with the digits from the limiting branch and the corresponding limiting label. The remaining tails in each of the finite and infinite sums are bounded by $\eta_{i_x(r)}$. As $r\to\infty$ this proves convergence of each center to the indicated frequency. Equation \eqref{eq:nearpeak} now gives the desired representation of $\alpha$ as a finite signed sum. The last assertion follows from Lemma~\ref{lem:offgeneral} applied to this representation.
\end{proof}

For a finite positive measure $\sigma$ on $\T$ with $\sigma(\{0\})=0$ define
\[
       L_\sigma(j)=\int_\T|\widehat\nu_j|^2\,d\sigma,\qquad
       L_\sigma(x)=\limsup_{r\to\infty} L_\sigma(i_x(r)).
\]
In the next statement a supremum of an empty collection of nonnegative numbers means zero.

\begin{proposition}\label{prop:local}
For every tree $T$,
\begin{equation}\label{eq:branchsup}
 \limsup_{j\to\infty}\int_\T|\widehat\zeta_j^T|^2\,d\sigma
              =\sup_{x\in[T]}L_\sigma(x).
\end{equation}
If positive, the supremum is attained. Moreover
\[
                \sum_{x\in\mathcal N} L_\sigma(x)
                                   \le \sigma(\T),
\]
where the sum is the supremum of finite subsums. In particular only countably many branches have positive value. The equality and attainment assertion in \eqref{eq:branchsup} also hold for the absolute values of the integrals of the transforms against any fixed finite complex measure $\tau$ with $|\tau|(\{0\})=0$, using the corresponding branch limsups.
\end{proposition}
\begin{proof}
The left hand side dominates each branch limsup. If it is positive, take a subsequence of stages on which the integrals tend to that positive value. The uniform laws on absent nodes contribute $o(1)$ by bounded convergence off zero. We can therefore restrict to present nodes. At any common prefix of infinitely many remaining nodes we can pass to an infinite subcollection sharing one more entry. Otherwise there is a subsequence escaping along siblings and Lemma~\ref{lem:escape} with bounded convergence gives a contradiction. Discarding at most the prefix itself at each step, we obtain by diagonal selection a subsequence tending in prefixes to some $x\in[T]$.

Infinitely many of these words must be actual prefixes of $x$. Otherwise Lemma~\ref{lem:prefixlimit} gives pointwise convergence of the transforms to zero off zero, contradicting the positive limit of the integrals. Restricting to actual prefixes yields the lower bound on $L_\sigma(x)$ equal to the left hand side. This proves \eqref{eq:branchsup} and attainment. The same argument works with the absolute value of an integral against $\tau$ by domination with $|\tau|$.

For countability define the Borel set
\[
       E_x=\{\alpha\ne0:
               \limsup_r|\widehat\nu_{i_x(r)}(\alpha)|>0\}.
\]
By Lemma~\ref{lem:prefixlimit}, $E_x\subseteq H_x$. Distinct $x,y$ have disjoint $E_x,E_y$. Indeed all late prefixes of $y$ are off the branch $x$, so Lemma~\ref{lem:offgeneral} gives convergence to zero there for each nonzero $\alpha\in H_x$. By bounded convergence outside $E_x$, $L_\sigma(x)\le\sigma(E_x)$. The stated sum bound follows by disjointness. For the complex measure version the branch limsup is at most $|\tau|(E_x)$ by the same argument.
\end{proof}

The proof distinguishes actual membership of a node on a branch from agreement to a long initial depth. The former is forced by an integral that stays positive. The first step of the argument, excluding escape along siblings, would yield only the latter.

\subsection{Necessity of the two countable sets}

Assume the fixed slots are all ergodic. Otherwise both conditions fail everywhere and one can take $F=G=\varnothing$. By Lemma~\ref{lem:removal} we work with $S,T'$ in the first two slots, using $T'$ for the second transformation to avoid confusion with a tree. Their common factor and its action $R$ in \eqref{eq:common} are fixed independently of the tree.

For centered $f\in L^2$ of that factor, on the ideal laws the squared norm of the difference average is
\[
                 \int|\widehat\zeta_j^T|^2\,d\sigma_f^R .
\]
The spectral measure has no mass at zero. By Lemma~\ref{lem:cycles}, \eqref{eq:realize} and \eqref{eq:endpoint}, the actual averages tend to zero on $f$ if and only if this expression tends to zero. Use Proposition~\ref{prop:local} and take a countable dense set of centered $f$. Uniform boundedness of the operators extends convergence from this dense set. We obtain a countable set $A$ of branches such that $D$ fails precisely when $[T]$ meets $A$.

The same reasoning gives a countable set $A_{\mathrm w}$ for failure of $\dw$. For each pair of centered vectors from the dense set use the complex spectral measure with Fourier coefficients $\ip{R^m f}{g}$, obtained by polarization. It has zero mass at zero because the vectors are centered and $R$ is ergodic. Scalar convergence at all initial segments is equivalent to convergence for the ideal laws by Lemma~\ref{lem:cycles}. Now apply the complex measure assertion of Proposition~\ref{prop:local}.

For the product test the only additional requirements are \eqref{eq:matched} at the nontrivial reciprocal frequencies. There are at most countably many because eigenvectors for distinct eigenvalues are orthogonal in separable spaces. For each such frequency apply Proposition~\ref{prop:local} with its unit point mass. This gives another countable set $A_P$ characterizing failure of $P$.

By Proposition~\ref{prop:joint}, detection means that $P$ and $\dw$ both hold while $D$ fails. Thus \eqref{eq:hits} holds with
\[
                  G=A_P\cup A_{\mathrm w},\qquad F=A\setminus G .
\]
This proves necessity in Theorem~\ref{thm:detection}.

\subsection{Realization of prescribed countable sets}

Let $F,G$ be disjoint countable sets of branches. We construct one ergodic action $R$ that detects precisely the trees in \eqref{eq:hits} when used in every slot. A product of Gaussian systems will impose the norm obstructions associated to $F$. A rotation will prevent the weak test from succeeding on any tree meeting $G$.

For each $y\in G$ choose a point $\beta_y=\alpha_y(b,+1)$ with one unsigned binary label, where on the right we use the notation of \eqref{eq:branchfreq}. Choose these points so that
\begin{equation}\label{eq:independent}
           \sum_{y\in G} m_y\beta_y\ne 0\quad\text{in }\T
\end{equation}
for every nonzero finitely supported integer vector $m$. Indeed, enumerate $G$. At each stage only countably many points are excluded by earlier choices, since a nonzero integer multiple has only finitely many preimages of a given point in the circle. The unsigned law is atomless by the proof of Lemma~\ref{lem:nonatomic}. This gives the choices inductively.

Let $R_{\rm rot}$ be translation by these frequencies on $\T^G$ with product Haar measure. Its finite-coordinate characters are total in $L^2$, by the usual density of trigonometric polynomials in finite dimensions followed by cylinder approximation. By \eqref{eq:independent} it is ergodic. Let $R_{\rm gau}$ be the countable independent product of the stationary Gaussian shifts with measures $\sigma_x$ for $x\in F$. The empty product in either construction is the one-point system.

The product $R_{\rm gau}$ is weakly mixing. For instance, for two finite tensors its correlations are products of correlations in the finitely many participating systems. Subtract the product of the limits, telescope, and use Lemma~\ref{lem:wm} on each coordinate, bounding the remaining factors by the products of the relevant $L^2$ norms. Density gives the weak mixing assertion. The product
\[
                           R=R_{\rm rot}\times R_{\rm gau}
\]
is ergodic. Indeed a weakly mixing transformation has no nonconstant eigenfunction, by testing an eigenfunction against itself in the weak mixing bound. Expanding an invariant function along the characters of $\T^G$, its coefficients would have to be eigenfunctions of $R_{\rm gau}$ with the reciprocal frequencies. Only the constant coefficient can remain and it must be constant.

If $y\in[T]\cap G$, the character of the $y$-coordinate has average multiplier of modulus tending to $1/2$ on the ideal stages $j=i_y(r)$, by \eqref{eq:coeff} and the tail estimate from Lemma~\ref{lem:weak}. Thus even the weak difference test fails by \eqref{eq:endpoint}. This prevents detection.

Suppose now that $[T]\cap G=\varnothing$. For every finite linear combination $\beta=\sum m_y\beta_y$ with $m\ne0$, no sufficiently late present node is a prefix of any of the participating $y$. Indeed each such $y$ has a prefix missing from $T$ and there are finitely many participating branches. By Lemma~\ref{lem:offgeneral} and the uniform-law bound we have
\begin{equation}\label{eq:rot}
                       \widehat\zeta_j^T(\beta)\longrightarrow0.
\end{equation}
We check the weak limit for the product action, which requires controlling the rotation and Gaussian components at the same time.

\begin{lemma}\label{lem:productweak}
For every tree $T$ and every $x\in\mathcal N$, define
$r_x(k)=\int\ee(k\alpha)\,d\sigma_x(\alpha)$. Then
\[
                  \sum_d\zeta_j^T(d)|r_x(d+m)|\longrightarrow0
                  \qquad(m\in\Z).
\]
\end{lemma}
\begin{proof}
It suffices to show convergence for the square by Cauchy--Schwarz. For $x\in[T]$ use Theorem~\ref{thm:gauss} and Proposition~\ref{prop:gausscriterion}. When $x\notin[T]$, write the square using two independent frequencies from $\sigma_x$. By symmetry we may use their sum in the exponent. This sum is nonzero almost surely. All sufficiently late present nodes are off $x$, so their transforms at that sum tend to zero by Lemma~\ref{lem:offgeneral}. The absent nodes have the uniform laws. Bounded convergence after multiplication by the fixed phase from $m$ proves the result.
\end{proof}

On the Gaussian product, take phases $f,g$ of finite linear combinations of coordinates in finitely many factors. Formula \eqref{eq:phase} applies since the product is jointly Gaussian. Now $c_d$ is a finite linear combination of $r_x(d+m)$ for finitely many $x\in F$. By Lemma~\ref{lem:productweak}, its absolute value averages to zero under $\zeta_j^T$. Consequently
\[
       \sum_d\zeta_j^T(d)
       \left|\ip{R_{\rm gau}^d g}{f}-\E g\,\overline{\E f}\right|
                  \longrightarrow0 .
\]
In correlations of products of such phases with characters of $\T^G$, two different characters give zero after integration over the rotation. For the same character in the two tests, there is only an extra factor $\ee(d\beta)$ in the last estimate, of modulus one. Equation \eqref{eq:rot} handles the constant correlation term for every nonconstant character. For the trivial character that term already equals the desired limit. The products of characters and phases have dense linear span. This proves weak convergence on the whole product action, first for the ideal laws and then for the actual differences by Lemma~\ref{lem:cycles}.

When $[T]$ meets $F$, the corresponding Gaussian coordinate gives the norm obstruction \eqref{eq:binarygap}. Since we are assuming $[T]\cap G=\varnothing$, the weak convergence established above gives $J$ and $P$ on the repeated action, as in Theorem~\ref{thm:laws}. Detection follows.

It remains to exclude detection when $[T]$ misses both prescribed sets. We verify the strong convergence on products explicitly. For a character $\chi$ of frequency $\beta$ and a real finite linear combination $Y$ of Gaussian coordinates, write
\[
          f=\chi\exp(iY),\qquad v=\E Y^2 .
\]
There is a finite positive measure $\tau$ of total mass $v$ such that
\[
   \E[Y R_{\rm gau}^d Y]=\int\ee(d\alpha)\,d\tau(\alpha),\qquad
   \tau=\sum_{x\in F_0}|p_x|^2\,\sigma_x ,
\]
where $F_0$ is a finite subset of $F$ and $p_x$ is the trigonometric polynomial of the coefficients of $Y$ on the $x$-coordinates. This follows by expanding the covariance and using independence across factors. In particular $\tau$ has no atoms.

Let $\lambda$ be any finite probability law on the integers. If $\tau^{*k}$ denotes the measure of sums under $\tau^{\otimes k}$, then
\begin{align}
 &\left\|\sum_d\lambda(d)R^d(f-\E f)\right\|_2^2
       = e^{-v}\,\ind_{\{\chi\ne1\}}|\widehat\lambda(\beta)|^2
                  \notag\\
 &\hspace{25mm}{}+ e^{-v}\sum_{k=1}^\infty\frac1{k!}
             \int|\widehat\lambda(\beta+\alpha)|^2
                                              \,d\tau^{*k}(\alpha).
                       \label{eq:convolution}
\end{align}
To see this, expand the square using two independent draws from $\lambda$. The uncentered correlation at their difference $d$ is
\[
           \ee(d\beta)e^{-v}
                \exp\left(\int\ee(d\alpha)\,d\tau(\alpha)\right).
\]
Expand the exponential, observing that the constant term in this expansion is removed by centering exactly when $\chi=1$. The series is absolutely bounded by the exponential of $v$ before the factor $e^{-v}$, so all interchanges are valid. Integrating the phase of the difference gives its squared transform, proving \eqref{eq:convolution}.

Take $\lambda=\zeta_j^T$. The first term vanishes in the limit by \eqref{eq:rot}. For every $k\ge1$, $\tau^{*k}$ is atomless, since conditioning on all but one summand leaves an atomless finite measure. The argument $\beta+\alpha$ is thus nonzero almost everywhere. It is a finite signed sum of branch frequencies from the finitely many branches involved in $\chi$ and $Y$, almost everywhere. Every one of those branches is eventually absent from the tree. Lemma~\ref{lem:offgeneral} and the uniform-law bound give convergence of the integrand to zero. The summable majorant $v^k/k!$ gives convergence of the whole sum. This proves strong convergence on a dense span and hence on all vectors. Pass to the empirical differences by Lemma~\ref{lem:cycles} and \eqref{eq:realize}.

If $G=\varnothing$, only the weakly mixing product is used. This completes the proof of Theorem~\ref{thm:detection}.

\subsection{The number of tests}

\begin{proof}[Proof of Theorem~\ref{thm:cardinal}]
Restrict to $T_x$ for $x\in\{0,1\}^{\N}$. Each of these trees has one infinite branch and so gives a failure, witnessed by the Gaussian shift for that branch by Proposition~\ref{prop:realize}. By Theorem~\ref{thm:detection}, for any fixed system the detectable $x$ in this family belong to a countable set. The mapping from $x$ to its tuple is continuous and injective. Indeed Theorem~\ref{thm:detection} with $F=\{x\}, G=\varnothing$ distinguishes $T_x$ from all the other singleton-branch trees. The compact family is therefore homeomorphic to Cantor space.

A union of $\kappa$ countable sets, for any infinite cardinal $\kappa$ strictly below the continuum, has size at most $\kappa$, so it cannot cover this family. This proves the lower bound without any assumption on the value or cofinality of the continuum.

For the upper bound, Proposition~\ref{prop:symbolic} supplies a detecting shift law whenever a tuple fails. There are at most continuum many such laws, since each is determined by the probabilities of countably many cylinders. The same bounds hold under the size restrictions because the two constructions already obey them.
\end{proof}

On the negative examples in Section~\ref{sec:plateau}, one Bernoulli transformation suffices. For the Cantor family, each fixed system covers only countably many examples. Theorem~\ref{thm:detection} quantifies this dependence even when a tree has many branches.

\section{Recovering a branch from a witness}\label{sec:recover}

The fixed-system description has a uniform counterpart. We take as the parameter for a witness an invariant law on the shift of Section~\ref{sec:symbolic}. This avoids making any choice of representatives of transformations modulo null sets. Fix either continuous realization $T\mapsto a(T)$ above.

\begin{proposition}\label{prop:recovery}
The relation
\[
  \mathscr R=\{(T,\nu)\in\Tr\times\mathscr M:
            \text{the shift with law }\nu\text{ detects }T\}
\]
is Borel. There is a Borel map $\Psi\colon\mathscr R\to\mathcal N$ such that $\Psi(T,\nu)\in[T]$. Conversely there is a continuous map $\Phi\colon\mathcal N\to\mathscr M$ such that
\[
                      x\in[T]\quad\Longrightarrow\quad
                                      (T,\Phi(x))\in\mathscr R .
\]
\end{proposition}
\begin{proof}
Borelness follows from the cylinder test polynomials, Lemma~\ref{lem:dense} and continuity of the tuple map. For the last assertion start with the binary law at the end of Section~\ref{sec:gaussian}. Given a binary sequence $\xi$ on $\Z$, assign each track at site $u\in\Z^\ell$ the value $\xi(u_1+\cdots+u_\ell)$. This is a continuous coding of the common shift in all slots. It is invertible on its image by reading the first track on the first coordinate axis. Its image law is invariant and depends continuously on the original binary law. Proposition~\ref{prop:realize} and the indicator bound prove detection for every tree with the given branch.

We give a direct rule for $\Psi$. On $\mathscr R$ the condition $J$ holds and $P$ holds by Proposition~\ref{prop:joint}. The first difference in order $(2,1)$ fails strongly by Lemma~\ref{lem:removal} and normality. Choose the first pair, in a fixed enumeration of cylinders $C$ and positive rational numbers $\varepsilon$, for which the endpoint errors satisfy
\begin{equation}\label{eq:large}
          \left\|D_{21,S_j}\ind_C-\nu(C)\right\|_2^2
                         >\varepsilon
                   \quad \text{for infinitely many }j.
\end{equation}
This is a Borel choice. To see existence, some cylinder witnesses failure at arbitrary times by density. Decompose its centered indicator into the component on the common factor and the component perpendicular to it. On the latter component the difference average tends to zero by \eqref{eq:range}. On the former it is the average \eqref{eq:common}. Convergence there is equivalent to convergence at all stage endpoints by Lemma~\ref{lem:cycles}, \eqref{eq:realize} and \eqref{eq:endpoint}. Hence an endpoint witness exists.

Call the indices satisfying the strict inequality marked. Only finitely many can be absent nodes. In fact the centered common component has spectral measure with zero mass at zero, so the uniform laws yield vanishing norm by \eqref{eq:spectral} and dominated convergence. The perpendicular component is already negligible. The same proof using Lemma~\ref{lem:escape} excludes an infinite subsequence of marked present nodes escaping along siblings.

Start at the root. Repeatedly take the least child with infinitely many marked present extensions. If there were none at some step, the infinitely many remaining extensions would give an escaping subsequence, a contradiction. Each test for infinitely many marked present extensions is Borel, since it uses countable operations on the Borel inequalities in \eqref{eq:large} and membership bits of the tree. Taking least choices successively therefore defines a Borel sequence. All its prefixes are in $T$ by the prefix property. This sequence is $\Psi(T,\nu)$.
\end{proof}

One interpretation is that the closed-witness representation of an analytic set by branches has been transferred to ergodic theory with recovery in both directions. In particular, allowing the test system to vary with the tuple still gives a limitation if one insists on Borel dependence.

\begin{corollary}\label{cor:noselection}
There is no Borel assignment of a detecting shift law to each failure in the compact image of either tree realization, even for the relative Borel structure on its set of failures. Countably many such assignments with the requirement that at least one detect each failure are also impossible.
\end{corollary}
\begin{proof}
Suppose first that there is one assignment. Compose with $T\mapsto a(T)$ on ill-founded trees and use Proposition~\ref{prop:recovery}. This gives a relatively Borel choice $x(T)\in[T]$ on $\Tr\setminus\WF$. Each coordinate of $x(T)$ can be extended to a Borel integer-valued function on all of $\Tr$. Indeed represent its relative level sets by ambient Borel sets, disjointize in order, and give any leftover points value zero. The resulting Borel map $\widetilde x\colon\Tr\to\mathcal N$ would satisfy
\[
                  T\notin\WF
              \quad\Longleftrightarrow\quad \widetilde x(T)\in[T].
\]
The right hand side is Borel, contradicting Lemma~\ref{lem:wf}. For countably many assignments, choose the first detecting one using the Borel relation $\mathscr R$. This gives the same contradiction.
\end{proof}

The negative selection result concerns a uniform rule across all failures. On the subfamily of trees $T_x$ consisting exactly of the prefixes of a single branch the branch is read continuously from the tree, and $\Phi$ gives a continuous choice. Even on this latter family Theorem~\ref{thm:cardinal} still requires continuum many different fixed systems.

\subsection{What the tests decide}

Three levels of information enter the answer. On a single system, under diagonal translation invariance, the product test reads reciprocal eigenvalues and the disagreement between weak and strong difference tests is confined to the common action. On the sequence side, logarithmic variation along a subsequence forces long constant intervals, reducing the problem to escape of the empirical measures on the discrete integers. Above that scale, the freedom to place mass over many nearby differences permits arbitrary trees.

The periodic coloring criterion remains valid without any translation hypothesis. In particular its rank bound applies to every analytic family of tuples known to satisfy the equivalence. The hardness proof already works within a family for which the implication from the product and strong differences to joint ergodicity is guaranteed. The complexity of that implication alone on arbitrary tuples is a separate question.

\end{document}